\documentclass[11pt,a4paper]{article}
\usepackage[top=28mm,bottom=27mm,left=29mm,right=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{graphicx,booktabs,array,enumitem,xcolor,fancyhdr}
\usepackage{lmodern}
\definecolor{teal}{gray}{.04}
\definecolor{ink}{gray}{0}
\definecolor{shade}{gray}{.25}
\usepackage[unicode,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={Alternating balance on continuous curves},
pdfsubject={Directional projections, ordered solution sets and a quasianalytic threshold}}
\setlist[itemize]{leftmargin=1.5em,topsep=3pt,itemsep=3pt}
\setlist[enumerate]{leftmargin=1.9em,topsep=3pt,itemsep=3pt}
\allowdisplaybreaks[2]
\newtheoremstyle{core}{9pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{core}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\source}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}#2}

\newcommand{\Oo}{\Omega}
\newcommand{\De}{\Delta}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\clO}{\overline\Omega}

\newcommand{\WH}{\mathrm{(W)}}
\newcommand{\SH}{\mathrm{(S)}}
\newcommand{\EH}{\mathrm{(E)}}
\newcommand{\PH}{\mathrm{(P)}}
\newcommand{\Cs}{\mathcal C}

\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\large\bfseries Kevin Cui}\hfill{\sffamily\small December 2026}\par\vspace{10pt}
{\noindent\color{ink}\bfseries\raggedright\fontsize{20}{25}\selectfont
Alternating balance on continuous curves\par}
\vspace{5pt}
\noindent{\sffamily\color{shade}Directional projections, ordered solution sets and a quasianalytic threshold}
\vspace{8pt}
\begin{abstract}
Cut a continuous curve in \(\R^n\) into \(n+1\) consecutive pieces.
Multiply their displacements by prescribed positive numbers, reversing
every second displacement. We study all cuts for which the sum vanishes.
Assume that every cut admits a unique positive choice of multipliers
up to scale, with full rank. Projection along the limiting first chord
then gives a curve with strictly oriented increments in one lower
dimension. The projected equations describe one compact arc along
which all cuts move to the right. The last equation has one solution
for every input precisely when the original increments are strictly
oriented. Weak orientation is equivalent to connectedness of every
solution set. A reversed determinant forces at least three solutions
on an open set of inputs. For log-convex Denjoy--Carleman classes we
obtain a dichotomy. In the quasianalytic case every solution set is
finite. In each nonquasianalytic class any prescribed nonempty compact
subset of a line occurs, up to affine rescaling of the first cut,
for any one choice of multipliers fixed in advance.
\end{abstract}

\section{The balance equation}\label{sec:problem}

Consider the parabola \(F(u)=(u,u^2)\) on \([0,1]\).
To balance three pieces with multipliers \(1,1,1\), choose \(0<x<y<1\)
such that
\[
       F(x)-\big(F(y)-F(x)\big)+F(1)-F(y)=0 .
\]
The first coordinate gives \(y=x+1/2\). Along this line the second
coordinate gives \(x=1/4\). For a graph \((u,f(u))\) with \(f(0)=0\)
and \(f(1)=1\) the same first step leaves a single equation
\(f(x+1/2)-f(x)=1/2\). Its zero set can be complicated.
We show that a reduction of this kind always exists under a
condition on the displacements at the two ends of the curve. The
condition does not prescribe a graph or any coordinates in advance.

\subsection{Orientation conditions}

Let \(F:[a,b]\to\R^n\) be continuous, \(a<b\). Unless specified
otherwise, \(n\ge2\). We write
\[
 \Oo=\{t:a=t_0<t_1<\cdots<t_n<t_{n+1}=b\},
 \qquad B_i=F(t_{i+1})-F(t_i).
\]
Only the \(n\) interior entries vary. A height vector \(h\)
has positive entries \(h_0,\ldots,h_n\), taken up to common scale.
Put
\begin{equation}\label{eq:balance}
       R_F(t,h)=\sum_{i=0}^n(-1)^i h_i B_i,\qquad
       X_h=\{t\in\Oo:R_F(t,h)=0\}.
\end{equation}
For an interval \(I=[x,y]\) put \(F[I]=F(y)-F(x)\).
Intervals are ordered, have positive length and may touch at
endpoints. They need not fill the parameter domain. Write
\[
 D_F(I_1,\ldots,I_n)=\det[\,F[I_1],\ldots,F[I_n]\,],
 \qquad
 \De_i=\det[\,B_0,\ldots,\widehat B_i,\ldots,B_n\,].
\]
We distinguish three assumptions, after one choice of orientation.
\begin{align*}
 \PH&\qquad \De_i>0\quad\text{for every }t\in\Oo,\quad 0\le i\le n,\\
 \WH&\qquad D_F(I_1,\ldots,I_n)\ge0\quad\text{for all ordered intervals},\\
 \SH&\qquad D_F(I_1,\ldots,I_n)>0\quad\text{for all ordered intervals}.
\end{align*}
Throughout we impose \(\PH\). We use \(\WH\) as an additional
hypothesis when needed. In a smaller dimension the number of columns
in each test changes with the dimension.

Condition \(\PH\) means precisely that for each \(t\) the \(B_i\)
have rank \(n\) and admit a balance with positive heights.
Indeed the cofactor vector spans the kernel. If all entries are
nonzero with the prescribed signs, the common orientation cannot
change on the connected domain \(\Oo\). We normalize \(h_0=1\).
Thus a cut determines its heights and its logarithmic ratios by
\begin{equation}\label{eq:ratios}
      h_i(t)=\De_i/\De_0,\quad
      \ell_i(t)=\log\frac{h_i(t)}{h_{i-1}(t)},\qquad
      \Phi(t)=(\ell_1(t),\ldots,\ell_n(t)).
\end{equation}
We ask whether prescribing the ratios determines the cut. The
answer depends on displacements deep inside the curve, which are
absent from the original test.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{threegraphs.pdf}
\caption{The same three heights and the same first equation \(y=x+1/2\).
The lower graphs plot \(2(f(x+1/2)-f(x))-1\) for
\(1/16\le x\le7/16\) on individual vertical scales. All three curves satisfy \(\PH\).
The examples are computed in Section~\ref{sec:graph}.}
\label{fig:three}
\end{figure}

\subsection{Main results}

The following statements summarize the results proved below.
Fibers always refer to the open simplex, so cuts of zero length
do not count as solutions.
\begin{theorem}[Projection and order]\label{th:main}
Under \(\PH\) the map \(\Phi:\Oo\to\R^n\) is proper and onto.
The limiting direction of the initial chord exists.
In coordinates \(F=(Y,f)\) obtained by projecting along this
direction, the curve \(Y\) satisfies \(\SH\) in dimension \(n-1\).
For every \(h\) the equation \(R_Y(t,h)=0\) in \(\clO\) defines
a single arc. Each cut moves strictly to the right along the arc.
Its endpoints have \(t_1=a\) and \(t_n=b\), respectively.
On this arc the remaining scalar equation has opposite signs
at the endpoints. Its zeros are precisely \(X_h\).
\end{theorem}

\begin{theorem}[Classification]\label{th:class}
Assume \(\PH\).
\begin{enumerate}
\item Every fiber is a singleton if and only if \(\SH\) holds.
In this case \(\Phi\) is a homeomorphism. One may replace any
collection of output ratios with the cuts of the same indices,
retaining unique solvability for arbitrary ordered prescribed cuts
and arbitrary remaining ratios.
\item Every fiber is connected if and only if \(\WH\) holds.
Under \(\WH\), each fiber with more than one point is an arc. All its moving cuts
lie in one maximal interval on which \(F\) lies in an affine
hyperplane.
\item If an ordered determinant is negative, a nonempty open set of
height ratios has at least three solutions per input.
For almost every input, in all three cases, the number of
solutions is finite and odd.
\end{enumerate}
It suffices in the tests for \(\WH,\SH\) to take consecutive
intervals, with neither endpoint of the whole curve prescribed.
\end{theorem}

Write \(\Cs_m\) for the class defined on compact subintervals by
\(\abs{f^{(j)}}\le A B^j j!\,m_j\) with a positive log-convex sequence
\(m=(m_j)_{j\ge0}\). The constants may depend on the subinterval.
Set \(S_m=\sum_{j\ge0}m_j/((j+1)m_{j+1})\).
\begin{theorem}[Possible solution sets]\label{th:regular}
Fix any positive \(h\) and \(n\ge2\).
\begin{enumerate}
\item If \(S_m=\infty\), every curve as above of class \(\Cs_m\) on
\((a,b)\) has finite \(X_h\). If the curve extends in this class across both
endpoints, the number is bounded uniformly over \(h\) for each
fixed curve.
\item If \(S_m<\infty\), for each nonempty compact \(K\subset\R\)
there is a curve of class \(\Cs_m\) on a neighborhood of the closed
interval satisfying \(\PH\) for which the first cuts in \(X_h\)
form a positive affine image of \(K\). The remaining cuts are
strictly increasing real analytic functions of the first cut,
restricted to that set.
\item For nonempty finite \(K\), a polynomial curve suffices. One can
specify positive integer multiplicities with odd sum, using the
scalar residual \(x\mapsto R_f(T(x),h)\) with the moment projection
of Section~\ref{sec:real}.
\end{enumerate}
\end{theorem}

The proofs use cofactor identities in Sections~\ref{sec:projection}--\ref{sec:coords},
a continuous reduction to one variable in Sections~\ref{sec:arc}--\ref{sec:classification},
and a construction on one of the cut intervals in Section~\ref{sec:real}.
Section~\ref{sec:qa} treats stationary parameters by an explicit local
change of variable. Section~\ref{sec:unbounded} shows why endpoint
regularity matters. We give two extensions, to separate weights on
the moving intervals and to several prescribed inputs on one
curve. The final example shows what can fail when an interior cut
is held fixed.

\subsection{Relation to earlier results}\label{sec:prior}

For equal heights the existence problem is a form of the
Hobby--Rice theorem \cite{HR,Pinkus}. The continuous formulation
in Aslam et al.\ \cite[Theorem 2.2]{Aslam} with two parts gives a
partition into at most \(n+1\) pieces with equal displacement sums.
Coalescing adjacent pieces of the same part produces alternating
signs. Under \(\PH\) there must be exactly \(n+1\) nonempty pieces
by the independence of the increments of any coarser full
partition. For an integrable Chebyshev system, Bojanov
\cite[Theorem 2, p.~38]{Bojanov} gives canonical points for an
asymmetric sign function with one weight for positive signs and
another for negative signs. Taking two positive constants gives
the case of heights constant on each parity class. We allow
independent heights for all positions, including unequal heights
of the same parity.

There is also an inverse problem for residues behind the moment
curve \(F(t)=(t,t^2,\ldots,t^n)\). Let
\(P(z)=\prod_{j=0}^{n+1}(z-t_j)\). The coefficients of the
point values \(F(t_j)\) in~\eqref{eq:balance} have sum zero and
annihilate every power through degree \(n\). They are proportional
to \(1/P'(t_j)\) by interpolation. The heights are proportional to
\(
 \big|\sum_{j=0}^i 1/P'(t_j)\big|
\).
Thus the all-real branch of polynomial vector fields provides a
different route to the moment example. In the classification of
Godin and Rousseau \cite[Sections 2, 3 and Theorem 7.4]{GR} the
\(n+1\) real gaps correspond to symmetric strips of the rectifying
coordinate \(\int dz/P(z)\). The transverse periods are pure
imaginary, with magnitudes \(2\pi\) times the displayed partial
sums in absolute value. Indeed closing across a gap encloses the
poles on one side, and taking the other side changes only the sign.
A real time homoclinic loop would give a nonzero real period,
impossible for these real residues.

Translation centers the roots, and a dilation changes all these
magnitudes by one common factor. Prescribing the endpoints and
the ratios corresponds to removing these two normalizations.
See also Gendron and Tahar \cite[Section 3]{GT} for isoresidual
fibers with labeled poles. Our proof applies directly to continuous curves and includes
order comparison for independently varied height ratios.

The distinction between a Chebyshev system and a complete
Chebyshev system is relevant to the projections below
\cite{Zalik}. The fixed-matrix sign rules belong to the classical
theory of positive maximal minors and variation
\cite[Theorem 1.1]{Karp}. For a related homeomorphism from a
simplex to Euclidean space, Farkas, Nagy and R\'ev\'esz
\cite[Theorem 1.1 and Section 6]{FNR} study neighboring differences
of maxima of sums of translates. Our data are neighboring
differences of logarithms of signed-balance coefficients.
The projection of a continuous curve under the endpoint test,
the converse from all fibers to determinant signs, and the
realization problem require information beyond a single fixed
matrix.

\section{A strict projection from endpoint data}\label{sec:projection}

We first pass from the \(n+1\) pieces of a full partition to arbitrary
disjoint intervals touching at least one end. Write \(\EH\) for the
condition that the images of any \(n+1\) distinct parameters including
\(a\) or \(b\) are affinely independent. Under \(\EH\) their ordered
affine determinants have one sign. The two connected sets of
configurations containing a given endpoint intersect. We take the
sign to be positive, with consecutive differences as columns.

\begin{lemma}[The endpoint test]\label{lem:anchor}
Condition \(\PH\) is equivalent to
\[
 D_F(I_1,\ldots,I_n)>0\qquad
 \text{if }\min I_1=a \text{ or }\max I_n=b .
\]
It implies \(\EH\). The increments of a partition of the whole
interval into at most \(n\) nonempty pieces are independent.
\end{lemma}

\begin{proof}
Only the forward implication needs proof. The point coefficients
in~\eqref{eq:balance} are
\begin{equation}\label{eq:d}
 d_0=-h_0,\quad d_j=(-1)^{j-1}(h_{j-1}+h_j)\quad(1\le j\le n),
 \quad d_{n+1}=(-1)^nh_n .
\end{equation}
Given \(n+1\) points containing an endpoint, add the missing
endpoint or an extra interior point. The enlarged family has one
affine relation up to scale, with all coefficients nonzero by
\eqref{eq:d}. This gives \(\EH\) and the independence assertion.

Refine a full partition to \(n+2\) nonempty pieces with increments
\(C_0,\ldots,C_{n+1}\). Their matrix has rank \(n\), as one sees
by merging two neighboring columns. Put two basis rows of the
kernel in a matrix and multiply column \(i\) by \((-1)^i\), obtaining
vectors \(u_i\in\R^2\). Choose the basis so that
\[
    \det[u_i,u_j]=\det[\,C_0,\ldots,\widehat C_i,\ldots,
                            \widehat C_j,\ldots,C_{n+1}\,],
                       \qquad i<j.
\]
This complementary minor identity follows by reducing \(n\)
independent columns to the identity and solving for the two free
coordinates. The change of kernel basis allows a common rescaling.
Neighboring determinants are positive, by first merging the pair
and then omitting it.

For every cut between columns \(k,k+1\), there is a functional
positive on \(u_0,\ldots,u_k\) and negative on the rest.
Indeed the alternating dependence on merging \(C_k,C_{k+1}\)
lifts by repeating the coefficient of the merged piece. After the
column signs have been applied, the coefficients change sign only
at that cut. Every proper consecutive block of the \(u_i\) thus
lies in one open half-plane. There the neighboring determinants
force strictly increasing angles in an interval of length \(\pi\).
Consequently, deleting any two columns except possibly the two
extreme ones leaves a positive determinant.

We record the elementary minor test needed to handle more gaps.
Suppose a \(p\)-row matrix has positive ordered maximal minors
whenever the chosen columns consist of a prefix, possibly empty,
and a subsequent consecutive block. Then every ordered maximal
minor is positive. For \(p=1\) this is immediate. Projecting
modulo the first column gives the same hypothesis in dimension
\(p-1\), so by induction all minors containing the first column
are positive. Number the columns starting at \(1\).
For a selection missing column \(1\), use induction on the span
of its indices. In the nonconsecutive case, let \(i,j\) be the
extremes, \(A\) the other selected indices and \(k\) a missing
index between them. With brackets in increasing order,
\begin{equation}\label{eq:plucker}
     [A1k][Aij]=[A1i][Akj]+[A1j][Aik] .
\end{equation}
This is the two-dimensional determinant identity modulo the
columns in \(A\). All factors other than \([Aij]\) are positive
by the two inductions.

In any fine partition, fix its first column and project the
others modulo it. To apply the test, lift the required selections
back. Each starts with a nonempty prefix and leaves at most
two gaps, one internal and one terminal. Merge each omitted block
into a single column. Two gaps are covered by the preceding
argument, one by \(\PH\), and none by \(\EH\). Thus all choices
containing the first column are positive. Reversing the order
proves the last-column assertion after a common orientation
adjustment. The desired intervals can themselves be taken as
columns of a partition.
\end{proof}

\subsection{A separating direction}

For \(W\) an ordered list of \(n-1\) interval increments, write
\(L_W(z)=\det[z,W]\). Opposite functionals below mean nonzero
negative multiples of each other.

\begin{theorem}\label{th:separator}
Under \(\EH\) the following conditions are equivalent.
\begin{enumerate}
\item \(\PH\) holds.
\item There is \(v\ne0\) with \(L_W(v)\ge0\) for all \(W\).
\item There is \(v\) with \(L_W(v)>0\) for all \(W\).
\item No two \(L_W\) are opposite.
\end{enumerate}
Every nonzero weak separator in (2) is strict. Under \(\PH\)
one such separator is
\[
     v_a=\lim_{x\downarrow a}
            \frac{F(x)-F(a)}{\norm{F(x)-F(a)}} .
\]
The signed terminal limit
\((-1)^{n-1}\lim_{x\uparrow b}(F(b)-F(x))/\norm{F(b)-F(x)}\)
has the same property. Both limits use a fixed endpoint, and
the resulting signed directions may coincide.
\end{theorem}

\begin{proof}
Assume \(\PH\). Fix an ordered basis of \(n\) interval increments
to the right of some \(r>a\), the last ending at \(b\).
Expand \(A(x)=F(x)-F(a)\) in this basis for \(a<x<r\), with
coordinates \(c_i(x)\). Each coordinate has a constant nonzero
sign by Lemma~\ref{lem:anchor}. For \(s<t\) in this range and
\(i<j\), the sign of \(c_i(s)c_j(t)-c_j(s)c_i(t)\) is also
fixed and nonzero. In the determinant replacing columns \(i,j\)
by \(A(s),A(t)\), subtract the first new column from the second.
Reordering now brings an initial interval to the front.
Every ratio of absolute coordinates is therefore monotone and
has an extended limit. On a sequence tending to \(a\), choose a
common index of maximum absolute coordinate. With that coordinate
as denominator the limits are all finite. Hence \(v_a\) exists.
Lemma~\ref{lem:anchor} gives \(L_W(v_a)\ge0\) for interior
intervals, and continuity gives the rest. Reversing the order
gives the stated sign for the final limit.

Suppose \(v\ne0\) is a weak separator and \(L_W(v)=0\) for some
\(W\). In the quotient by \(v\), at least one of the chosen
intervals has subincrements failing to span the quotient.
Otherwise choose one subincrement from each interval, in turn,
independent after projection. Splitting each column at the
new endpoints expresses \(L_W(v)\) as a sum of nonnegative
terms, one strictly positive.

Inside that interval take \(n-1\) consecutive pieces with
increments \(W_1,\ldots,W_{n-1}\), now denoted by \(W\).
Complete them by an actual prefix \(A\) and suffix \(T\).
By \(\EH\), both \(\det[A,W]\) and \(\det[W,T]\) are positive.
Dependence in the quotient gives \(v=\sum_i c_i W_i\).
Inserting this in
\[
 \det[v,W_{\widehat i},T]\ge0,\qquad
 \det[v,A,W_{\widehat i}]\ge0
\]
gives \((-1)^{i-1}c_i\ge0\) and \((-1)^ic_i\ge0\).
Thus \(v=0\), a contradiction.

Strict separation rules out an opposite pair. Finally suppose
\(\PH\) fails. The two outer minors \(\De_0,\De_n\) are positive
by \(\EH\). If an interior minor is negative, shrink the omitted
piece continuously to zero, keeping all others nondegenerate.
The limiting determinant is positive by \(\EH\). Hence there
is a full nondegenerate partition with \(\De_i=0\) for some
\(0<i<n\). Write
\(L_{jk}(z)=\det[z,B_{\widehat j,\widehat k}]\) for \(j<k\).
Expansion on the basis \(B_0,\ldots,B_{n-1}\) gives
\[
          \De_i L_{0n}=\De_0 L_{in}+\De_n L_{0i}.
\]
The two functionals on the right are nonzero and opposite,
proving the last implication.
\end{proof}

Choose positively oriented coordinates \(F=(Y,f)\) with \(Y\)
the projection modulo \(v_a\), oriented so its ordered determinants
are positive. Equivalently the last positive coordinate direction
can be taken along \((-1)^{n-1}v_a\). Thus \(Y\) satisfies
\(\SH\). Repeating the construction gives projections in all
smaller dimensions, ending in a strictly increasing linear
coordinate. With the constant function adjoined, the lower
levels give a complete Chebyshev system, since a consecutive
increment determinant is an affine evaluation determinant.

\begin{corollary}\label{cor:consecutive}
Under \(\PH\), either of the tests \(\WH,\SH\) can be restricted
to consecutive intervals.
\end{corollary}
\begin{proof}
Use the same induction on the span of selected indices as
in~\eqref{eq:plucker}, putting \(v_a\) before the entire list
of increments. Every maximal minor containing this first column
is strictly positive. The equality propagates the sign of the
consecutive minors, allowing zero in the weak case.
\end{proof}

The endpoint condition \(\EH\) alone does not suffice.
A circular arc \(F(t)=(\cos t,\sin t)\), \(0\le t\le L\) with
\(\pi<L<2\pi\), has no three points on a line. The two extreme
arcs of equal length \(\epsilon\) have increment determinant
\(4\sin^2(\epsilon/2)\sin(L-\epsilon)<0\) for small \(\epsilon\).

\subsection{A graph test and three explicit fibers}\label{sec:graph}

For \(F(t)=(t,\ldots,t^{n-1},f(t))\) on \([0,1]\) with
\(f\in C^n\), the first \(n-1\) coordinates already satisfy
\(\SH\). Thus \(\PH\), with the indicated orientation, holds if
and only if
\begin{equation}\label{eq:L}
     L(t)=\int_0^t u^{n-1} f^{(n)}(u)\,du,\qquad
     J(t)=\int_t^1(1-u)^{n-1} f^{(n)}(u)\,du
\end{equation}
are both nonnegative and neither vanishes throughout any
open interval in \((0,1)\).

Indeed the affine determinants containing 0 or 1, after removal
of positive factors, are divided differences of order \(n-1\)
of \((f(t)-f(0))/t\) or \((f(1)-f(t))/(1-t)\), respectively.
Their derivatives of order \(n-1\) are \(L(t)/t^n\) and
\(J(t)/(1-t)^n\), as follows by differentiating the integral
for each secant slope.

We use here and below the elementary identity
\begin{equation}\label{eq:HG}
   q!\,g[u_0,\ldots,u_q]=
       \mathbb E\,g^{(q)}\Big(\sum_{j=0}^q\theta_j u_j\Big),
\end{equation}
where \(\theta_j\ge0,\ \sum\theta_j=1\) have the uniform
distribution on the simplex. To check it, integrate first along
the segment varying \(\theta_0,\theta_q\) with their sum fixed.
The fundamental theorem of calculus gives the divided difference
recursion, with the two boundary faces integrated in dimension
\(q-1\). The uniform density in the first \(q\) coordinates is
\(q!\). This proves sufficiency of the signs in~\eqref{eq:L},
and coalescing arguments prove necessity. The same computation
with general affine determinants and Corollary~\ref{cor:consecutive}
gives \(\WH\) exactly for \(f^{(n)}\ge0\), and \(\SH\) when in
addition this derivative has no interval of zeros.

For Figure~\ref{fig:three}, put \(q(t)=t(1-t)\). We use the three
functions
\[
 f_1(t)=t^2,\qquad
 f_2(t)=t-\min\{q(t),7/64\},\qquad
 f_3(t)=t^2+\tfrac{32}{11}q(t)^2.
\]
Each has strictly increasing secant slopes to both endpoints.
For \(f_2\) check each of its three pieces separately. For \(f_3\)
the derivative of the left slope is
\(1+(32/11)(1-t)(1-3t)\ge1/33\), and reflection gives the other
one. This proves \(\PH\) also for the nonsmooth example.
For the equal heights of the introduction, the second function
balances exactly on \([1/8,3/8]\) in the first cut.
For the third the residual in the figure is
\[
       2(x-1/4)\left[1-\tfrac{32}{11}
                  \big(3/8-2(x-1/4)^2\big)\right].
\]
The three roots \(1/8,1/4,3/8\) are all simple.

\section{Length and limiting chords}\label{sec:tangents}

The endpoint test implies useful regularity, even in the absence
of a given differentiable parametrization. We establish it before
passing to the inverse problem.

\begin{proposition}\label{prop:length}
Under \(\PH\) with \(n\ge2\) there is a constant \(C_F\) such that
\[
         \operatorname{length} F|_{[s,t]}
                     \le C_F\norm{F(t)-F(s)},\qquad a\le s<t\le b .
\]
For \(n\ge3\) the curve also has finite total curvature, in the
sense of a uniform bound on the turning angles summed along all
inscribed polygons.
\end{proposition}

\begin{proof}
On \([a,r]\), \(r<b\), take consecutive pieces with increments
\(U_1,\ldots,U_n\) to the right of \(r\), ending at \(b\).
They have positive determinant. The forms
\[
 H_i(Z)=\det[Z,U_1,\ldots,\widehat U_i,\ldots,U_n],
 \qquad H_*=H_{n-1}+H_n
\]
give a dual basis on using \(H_1,\ldots,H_{n-1},H_*\).
Each is positive on every nonempty increment of the left interval
by Lemma~\ref{lem:anchor}. For \(H_*\), merge the last two pieces.
The norm of any such increment is thus controlled by the sum of
its positive coordinates. These telescope on summing over any
subdivision, proving the length bound there. Use the reflected
argument on an overlapping final interval. Pairs contained in
neither common interval have a positive lower bound on their
chord lengths by compactness and injectivity, giving the global
estimate.

For \(n\ge3\) use \(H_1(F)\) as the horizontal coordinate on
the left interval. Every other coordinate of this basis is an
increasing strictly concave function of it. In fact, for ordered
increments \(X,Y\) in that interval and \(2\le i<n\),
\begin{align*}
 H_1(X)H_i(Y)-H_1(Y)H_i(X)
       =-\det[U_1,\ldots,U_n]\det[X,Y,U_{\widehat 1,\widehat i}]<0.
\end{align*}
For \(H_*\) add the identities for \(i=n-1,n\), keeping the
merged final piece in the second determinant. This step uses
\(n\ge3\). Thus successive slopes decrease, and they are
bounded above by the limiting initial slopes, which are finite
since \(H_1(v_a)>0\).

The map from this bounded set of slope vectors to unit directions
in the original coordinates is Lipschitz. Hence the total
variation of chord directions is bounded. For unit vectors the
angle is at most \(\pi/2\) times the chord length. Apply the
reflected argument on the right. Splitting at a fixed interior
point leaves at most two further turns involving a crossing chord.
\end{proof}

In dimension two let \(\chi\) be a smooth cutoff near \(1/2\)
supported in \((1/4,3/4)\). For \(s=t-1/2\) take
\[
            F(t)=\big(t,t^2+\eps\chi(t)s^3\sin(1/s)\big)
\]
with the continuous value at \(s=0\). This \(C^1\) perturbation
preserves both endpoint slope tests for all sufficiently small
\(\eps>0\). At \(s=1/(j\pi)\) the added derivative is
\(-\eps(-1)^j/(j\pi)\) for large \(j\), so the bounded slopes have
infinite total variation, as do their angles. Chords approximating
the tangents at finitely many of these points give inscribed
polygons of unbounded total turning.

Call any limit of unit chords with both parameters tending to
\(x\) a \emph{limiting direction at \(x\)}. The chords are taken
in increasing parameter order.

\begin{lemma}\label{lem:directions}
For a curve in \(\R^p\) satisfying \(\SH\), a list of limiting
directions at \(p\) distinct ordered interior points has positive
determinant. One may replace any of these by nonempty ordinary
increments in the same order, provided the points are outside
the interiors of the intervals and the intervals have disjoint
interiors.

For \(F=(Y,f)\) as in Theorem~\ref{th:separator}, every limiting
direction of \(F\) at an interior point projects to a nonzero
vector. Any \(n-1\) such vectors at distinct ordered interior
points have strictly positive projected determinant.
\end{lemma}

\begin{proof}
All relevant determinants of limiting directions are nonnegative
by taking limits. If some directions are dependent, take a
minimal dependence on \(k\le p\) of them. Necessarily \(k\ge2\).
To their right insert \(p-k+1\) ordered ordinary increments so
the rank becomes \(p\). This is possible since each open gap
spans \(\R^p\) by \(\SH\), and one may take separate subintervals.

The dependence on the resulting \(p+1\) columns is unique.
By the cofactor formula its first two coefficients are nonzero
and of opposite signs. Now insert one of the extra increments
between the first two dependent directions, placing the others
to the right as before and again completing the rank. The same
dependence must have those two coefficients of like signs,
a contradiction.

For a mixed list, choose interior subincrements in the interval
slots to complete the directions to a basis. Expand by subdivision.
Every term is nonnegative, also for a limiting direction at a
shared endpoint, by first shrinking intervals slightly. One term
is positive. This proves the assertion for a strict curve.

Suppose a limiting direction for \(F\) at an interior point
equals \(c v_a\). Place \(n-1\) intervals to its right, ending
at \(b\). Passing to the limit in the endpoint test gives
\(c\ge0\). Put instead one initial interval before the point
and \(n-2\) intervals after it. Passing \(v_a\) across the
first column gives \(c\le0\). This is impossible. Projection
followed by normalization now gives limiting directions for
\(Y\), to which the first assertion applies.
\end{proof}

The restriction to interior points is necessary. A semicircle
has \(\SH\), but its two endpoint tangent directions are opposite.

We will use a quantitative consequence. Parametrize \(F\) by
arclength and take \(n-1\) separated compact intervals in the
interior. Choose a chord in each and divide it by the length of
its parameter interval. Their projected determinant has a
uniform positive lower bound. Indeed in a convergent subsequence
each collapsing chord has a nonzero limiting vector by
Proposition~\ref{prop:length}, and the preceding lemma applies,
including its mixed version. An identical argument applies to
\(n\) chords of \(F\) itself if it satisfies \(\SH\).

\section{From ratios to cuts}\label{sec:coords}

We begin with \(\SH\), including the elementary one-dimensional
case of a strictly increasing function. We will use only
continuity in the order assertions. A sign comparison in the
forward direction even survives under \(\PH\) for \(n\ge2\).

\subsection{Boundary control}

For a set \(I\subset\{1,\ldots,n\}\) form
\[
 \Phi_I(t)_j=
 \begin{cases}
      \ell_j(t)&j\in I,\\
      t_j&j\notin I .
 \end{cases}
\]
Its target \(V_I\) consists of all data whose prescribed positions
are strictly ordered in \((a,b)\), with no restrictions on the
logarithmic ratios. For fixed prescribed positions one may also
view the map in just the \(\abs I\) free variables.

\begin{lemma}\label{lem:proper}
For \(F\) satisfying \(\PH\), every \(\Phi_I:\Oo\to V_I\) is
proper, of degree one, and onto. The same holds at fixed
prescribed positions in the free variables.
\end{lemma}
\begin{proof}
Scale \(h(t)\) so its entries sum to one. If a sequence of cuts
approaches the boundary, any limiting height vector is supported
on the collapsed pieces. Indeed, at most \(n\) pieces survive
and their increments are independent by Lemma~\ref{lem:anchor}.
For \(n=1\) the same observation uses \(F(a)<F(b)\).
Normalize the vector of reciprocal lengths
\(g_i=1/(t_{i+1}-t_i)\) in the same way. It has the same support
property in the limit. Interpolate linearly between the two
normalized vectors, then take the specified ratios.

If the output stays in a compact subset of \(V_I\), the prescribed
positions and endpoints separate the partition into blocks with
positive limiting lengths. Log ratios within each block are
bounded, hence the limiting heights of the interpolated vector
are either all positive there or all zero. At least one block
is positive, and it contains a surviving piece. This rules out
a boundary limit, uniformly in the homotopy.

The reciprocal-length map has an explicit inverse on each block,
by using the ratios and the length sum. Its Jacobian in the
free positions has quadratic form
\[
       \sum_{i=0}^n\frac{(v_{i+1}-v_i)^2}{t_{i+1}-t_i},
           \qquad v_0=v_{n+1}=0,\qquad v_j=0\ (j\notin I),
\]
which is positive definite. The full map has the same determinant
by expansion in the position rows. Homotopy invariance of
Brouwer degree gives degree one and surjectivity
\cite[Section 3]{degree}. For each target one may work on a
relatively compact open neighborhood of the inverse images
throughout the homotopy.
\end{proof}

\begin{lemma}\label{lem:homeo}
Under \(\SH\), the map \(\Phi:\Oo\to\R^n\) is a homeomorphism.
\end{lemma}
\begin{proof}
Take two cuts \(t,u\) sufficiently close to a fixed configuration,
so that the intervals of motion are separated. If the normalized
heights agree, subtraction gives
\[
       \sum_{j=1}^n d_j \big(F(u_j)-F(t_j)\big)=0 .
\]
The nonempty motion increments are independent. In fact any
ordered list of at most \(n\) nonempty intervals has this property
by subdividing to exactly \(n\) pieces and then summing disjoint
groups of columns. Thus \(u=t\).

By invariance of domain, \(\Phi\) is a local homeomorphism.
A proper local homeomorphism onto Euclidean space is a covering.
Indeed each fiber is compact and discrete, and hence finite.
Choose disjoint inverse neighborhoods around its points.
Shrinking their common target neighborhood excludes other sheets
by properness. The source is connected and the target simply
connected, giving just one sheet.
\end{proof}

\subsection{Two order comparisons}

\begin{lemma}\label{lem:forward}
Under \(\PH\) with \(n\ge2\), moving \(t_j\) alone to the right
strictly increases \(\ell_j\) and strictly decreases every
\(\ell_i\) with \(i\ne j\). For \(n=1\) the increase holds
under \(\SH\).
\end{lemma}

\begin{proof}
Insert both positions at the moving cut. The refined partition
has \(n+2\) pieces. Put the two signed balance vectors, old first,
in the rows of a matrix, repeating the coefficient of a piece
split by the extra point. The minor on columns \(j-1,j\) is
\((h_{j-1}+h_j)h'_{j-1}>0\), with primes denoting the new heights.
These rows form a kernel basis. As in the proof of
Lemma~\ref{lem:anchor}, their minor on columns \(s<k\) equals a
common multiple of \((-1)^{s+k}\) times the complementary ordered
minor of increments. The common multiple is negative by the
computed minor. All complementary minors used below are positive
by the endpoint test.

Remove the column of the small piece swept out by \(t_j\).
The rows now contain the original and new signed heights.
The minor on consecutive remaining columns \(i-1,i\) has the
sign of \(h_i/h_{i-1}-h'_i/h'_{i-1}\). In the refined list
those two columns were consecutive, except when \(i=j\), in
which case there was one column between them. No such pair
removes both extreme columns for \(n\ge2\). This gives the signs.
In dimension one the ratio is
\((F(t_1)-F(a))/(F(b)-F(t_1))\).
\end{proof}

\begin{lemma}\label{lem:inverse}
Under \(\SH\), if \(\Phi(u)\ge\Phi(t)\) coordinatewise, with
at least one strict inequality, then \(u_j>t_j\) for every \(j\).
\end{lemma}

\begin{proof}
First assume the configurations are sufficiently close. Put
\(e_j=\sgn(u_j-t_j)\). For \(e_j\ne0\) let \(V_j\) be the
increment along the interval between them in increasing order.
For \(e_j=0\) choose a short interval starting at \(t_j\).
Use separated intervals with room left in each intervening gap.
Write \(V=[V_1,\ldots,V_n]\) and define
\begin{equation}\label{eq:rows}
        c_{ji}=(-1)^{j+i} h_i (V^{-1} B_i)_j ,
                     \qquad 1\le j\le n,\quad 0\le i\le n .
\end{equation}

Then
\begin{equation}\label{eq:signs}
        \sum_i c_{ji}=0,\qquad
        c_{ji}<0\ (i<j),\qquad c_{ji}>0\ (i\ge j).
\end{equation}
The sum is the old balance. For the signs replace \(V_j\) by
\(B_i\) in Cramer's rule. Any other motion interval overlapping
\(B_i\) in positive length is contained in it at one end. Subtract
these whole columns, leaving a nonempty interval. Restoring
order takes \(j-i-1\) interchanges if \(i<j\), and \(i-j\)
if \(i\ge j\). This proves~\eqref{eq:signs}.

Let \(r_i=h_i(u)/h_i(t)\). Expanding the new balance around the
old cuts and applying \(V^{-1}\) gives
\begin{equation}\label{eq:motion}
    \big(h_{j-1}(u)+h_j(u)\big)e_j=\sum_i c_{ji}r_i .
\end{equation}
The input hypothesis says the \(r_i\) are nondecreasing and
nonconstant. Subtract \(r_j\) from each \(r_i\) on the right.
By~\eqref{eq:signs} the sum is strictly positive, for every \(j\).
For general configurations take the preimage of the segment
between their log ratios. By Lemma~\ref{lem:homeo} it is a
continuous path in the open simplex. A finite subdivision lets
us repeat the local argument.
\end{proof}

\subsection{Mixed data and derivatives}

\begin{theorem}\label{th:mixedS}
Under \(\SH\), each \(\Phi_I:\Oo\to V_I\) is a homeomorphism.
If any of the prescribed data increase and none decreases, every
free position increases strictly.
\end{theorem}
\begin{proof}
Let \(\Phi_I(u)\ge\Phi_I(t)\), and take the componentwise minimum
\(w=\min(t,u)\), still strictly ordered. At entries where
\(w_j=t_j\), Lemma~\ref{lem:forward} gives \(\ell_j(w)\ge\ell_j(t)\).
At the other entries \(j\in I\) it gives
\(\ell_j(w)\ge\ell_j(u)\ge\ell_j(t)\). The comparisons can be
made by moving the other cuts left in order from left to right.

Lemma~\ref{lem:inverse} and injectivity imply \(w=t\), that is
\(u\ge t\). Applying this both ways gives injectivity for the
mixed map. If some input changed, \(u\ne t\). A stationary free
position would see its own log ratio decrease strictly as the
others moved to the right, a contradiction. Lemma~\ref{lem:proper}
and invariance of domain finish the proof.
\end{proof}

\begin{proposition}\label{prop:jac}
Under \(\PH\), at a configuration where the curve is differentiable
at all cuts,
\begin{equation}\label{eq:jac}
 \det D\Phi(t)=
 \frac{\det[F'(t_1),\ldots,F'(t_n)]}{\De_0\prod_{i=1}^n q_i},
 \qquad q_i=\frac{h_i}{h_{i-1}+h_i}.
\end{equation}
Under \(\SH\), if \(F\) is \(C^1\) in the interior and has nonzero
velocity there, all mixed maps are \(C^1\) diffeomorphisms.
The Jacobian of \(\Phi\) and every nonempty principal submatrix
are nonsingular M-matrices with strictly positive inverses.
\end{proposition}
\begin{proof}
At fixed heights the derivative of~\eqref{eq:balance} in \(t_j\)
is \(d_j F'(t_j)\). At fixed cuts its derivative in \(\ell\)
is the matrix with columns \((-1)^i h_i B_i\), \(1\le i\le n\),
times the lower triangular matrix of ones on and below the
diagonal. This proves~\eqref{eq:jac}.

Now assume the strict hypotheses. The tangent determinant is
strictly positive by Lemma~\ref{lem:directions}. Using \(V_j=F'(t_j)\)
in~\eqref{eq:rows}, the same sign computation holds by the mixed
assertion of that lemma. Differentiating the balance gives
\[
         \frac{\partial t_j}{\partial\ell_k}
         =\frac{\sum_{i=k}^n c_{ji}}{h_{j-1}+h_j}>0.
\]
Each row increases up to the diagonal and decreases thereafter.

All off-diagonal entries of \(M=D\Phi\) are nonpositive by
Lemma~\ref{lem:forward}. In fact they are negative. In the
differentiated equation the column for index \(i\) of the log
ratios is the signed tail sum of the balance columns. Omit
this column, use the equal and opposite prefix sums on its left,
and difference successive columns separately on each side.
The remaining columns span precisely the increments with indices
other than \(i-1,i\). Replacing the omitted column by \(F'(t_j)\)
gives a nonzero determinant by Lemma~\ref{lem:directions}.
Cramer's rule proves strictness.

Take \(v=M^{-1}\mathbf 1>0\). Every principal submatrix satisfies
\(M_{II}v_I>0\). Scaling its columns by \(v_I\) gives strict
row diagonal dominance with positive diagonal. After a positive
row scaling the matrix is \(\Id-P\), with \(P\) nonnegative,
positive off the diagonal and of row sums less than one.
Its geometric series proves strict positivity of the inverse.
The mixed Jacobian has determinant \(\det M_{II}>0\).
\end{proof}

Positive entries of the inverse do not entail positivity of
all its minors. On the moment curve \((t,t^2,t^3)\) in \([0,1]\)
at the cuts \(1/4,1/2,3/4\), the inverse Jacobian is
\[
   \begin{pmatrix}
      23/192&1/24&5/192\\
      1/18&5/36&1/18\\
      5/192&1/24&23/192
   \end{pmatrix}.
\]
The first two rows and last two columns give determinant \(-1/768\).

\section{One arc of candidates}\label{sec:arc}

Fix any orientation-preserving linear splitting \(F=(Y,f)\)
for which \(Y\) satisfies \(\SH\), the same for all heights.
Theorem~\ref{th:separator} supplies one such splitting.
Different choices can give different candidate arcs. Consider the closed simplex for the projected
balance. Write
\begin{equation}\label{eq:arc}
       Z_h=\{t\in\clO:R_Y(t,h)=0\},\qquad
       \rho_h(t)=(-1)^{n-1} R_f(t,h).
\end{equation}

\begin{theorem}\label{th:arc}
The set \(Z_h\) is a compact arc strictly increasing in every cut.
Its only boundary configurations are \(t_1=a\) at the left
end and \(t_n=b\) at the right end. Normalizing the range of
\(t_1\) to \([0,1]\) gives a parametrization continuous jointly
in the parameter and \(h\).
The scalar \(\rho_h\) is negative at the left end and positive
at the right end. Its zero set on the arc equals \(X_h\).
For two nearby configurations \(t<u\) on the arc,
\begin{equation}\label{eq:diff}
    \rho_h(u)-\rho_h(t)=c\,D_F([t_1,u_1],\ldots,[t_n,u_n])
                   \quad\text{for some }c>0 .
\end{equation}
\end{theorem}

\begin{proof}
At the boundary there must be exactly \(n\) surviving pieces.
Fewer would be independent in \(Y\). An interior piece cannot
collapse, since the neighboring surviving coefficients would
then have like signs, contrary to the alternating dependence
in dimension \(n-1\). Only the first or last piece can collapse.
In each of these cases use the \(n\) remaining heights in
Lemma~\ref{lem:homeo} for \(Y\). Each gives just one boundary
configuration.

Near an interior solution fix any one coordinate. The map
from the other \(n-1\) cuts to \(R_Y\) is locally injective.
Indeed, subtracting close configurations gives a dependence on at
most \(n-1\) separated motion intervals, which is impossible.
Invariance of domain gives a continuous local inverse.
The fixed coordinate contributes just a translation of the
right hand side, so a small change in it gives a unique local
solution. At a boundary solution use the cut meeting the endpoint
as the free parameter, moving it inwards.

Between two distinct nearby candidates all cuts must move,
by the same independence argument. Their directions agree
because the dependence on their positively ordered motion
increments has alternating signs, as do the \(d_j\). Thus we
can continue in \(t_1\) to the left from any interior candidate.
At the infimum of an interval of continuation all coordinates
have limits by monotonicity. The limit is a candidate, and
a local inverse would continue the arc if the limit were interior.
It cannot be the right boundary where \(t_n=b\).
Hence we reach the unique left boundary configuration.
The same argument reaches the right boundary. Any two such
continuations coincide near the left end and then everywhere by
local uniqueness. This proves the arc assertion. Its endpoints
depend continuously on \(h\) by the lower-dimensional inverse.
After a linear normalization of the first cut, compactness of
\(\clO\) and uniqueness at the limiting parameter give joint
continuity.

For \(t<u\) sufficiently close write \(V_j=F(u_j)-F(t_j)\) and
let \(M_j>0\) denote the determinant of the projected columns
after omitting column \(j\). The difference of the two equations
for \(Y\) yields
\[
                d_j=(-1)^{j-1}cM_j,\qquad c>0 .
\]
Expansion along the last row gives~\eqref{eq:diff}.
At a boundary configuration use the same expansion with the \(n\)
surviving pieces. Their full determinant is positive by
\(\EH\). Their first coefficient is negative after the first
piece collapses and positive after the last piece collapses.
This gives the two endpoint signs. The zero set assertion
follows from~\eqref{eq:arc}.
\end{proof}

In particular, all solutions for the same heights are totally
ordered, even if the curve has negative interior determinants.
One additional cut, of \emph{any} index, distinguishes the
solutions for complete height data. Choosing a cut in place
of its own ratio is a different operation, considered in
Section~\ref{sec:mixed}.

In arclength coordinates, the interior of \(Z_h\) is locally
bi-Lipschitz over each one of its cut coordinates. To see this,
divide the motion columns by their parameter lengths.
Their projected maximal minors are locally bounded above and
away from zero by Lemma~\ref{lem:directions} and the observation
following it.

The kernel vector of this rescaled matrix has entries
\(d_j(u_j-t_j)\), so the ratios of the parameter changes are
locally controlled. Even without reparametrizing \(F\), the
coordinate \(\sum_j t_j\) measures the \(\ell^1\) distance exactly
along \(Z_h\).

\begin{example}\label{ex:cubic}
Take \(F(t)=(t,t^2,t^3)\) and \(h=(1,1,1,1)\) on \([0,1]\).
Here we use the projection to \(Y=(t,t^2)\), which already has
\(\SH\). With \(x,y,z\) denoting the three cuts,
\[
    y=x+z-\tfrac12,\qquad z=\frac{3/4-x}{1-2x},
    \qquad 0\le x\le1/4 .
\]
The last equation is \(2(x^3-y^3+z^3)-1=0\). Its unique zero
has \(x=(2-\sqrt2)/4,\ y=1/2,\ z=1-x\).
\end{example}

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{candidate.pdf}
\caption{The candidate arc in Example~\ref{ex:cubic}. On the left
each labeled graph is a position in a single partition. All three
move as the first cut varies. The graph on the right retains only
the last equation.}
\label{fig:arc}
\end{figure}

\subsection{Two descriptions of the same incidence set}

There is a useful converse to the parametrization in heights.
At a fixed interior cut \(t\), the signed matrix of the \(n+1\)
projected increments has rank \(n-1\). A kernel vector with
initial entry 1 and final entry 0 has all intermediate entries
positive by the strict minors. A second vector with initial
entry 0 and final entry 1 has the same property. They span the
kernel, by their endpoint entries. Denote them by \(A(t),B(t)\)
in this paragraph. Consequently
\[
    \{h:h_0=1,\ h_i>0,\ R_Y(t,h)=0\}
                   =\{A(t)+r B(t):r>0\}.
\]
Thus the interior incidence set can be parametrized either
by \(t\) and \(h_n/h_0\), or by \(h\) and the normalized first
cut. The remaining scalar balance is affine in \(r\) in the
first parametrization, and, as the curve varies, can realize any nonempty compact
subset of a line as the first cuts of its zeros in the second,
up to a positive affine rescaling.

\section{The geometry of all fibers}\label{sec:classification}

\begin{lemma}[A vanishing determinant]\label{lem:flat}
Assume \(\PH,\WH\). If \(D_F(I_1,\ldots,I_n)=0\), the whole
curve from the beginning of \(I_1\) to the end of \(I_n\)
lies in a single affine hyperplane.
\end{lemma}
\begin{proof}
First take any consecutive list of increments \(B_1,\ldots,B_N\)
from a finite grid. Suppose a selection of \(n\) columns including
\(1,N\) has determinant zero. Every consecutive \(n\)-tuple
inside this span then has determinant zero. To prove this,
induct on \(N\), the case \(N=n\) being immediate. When \(N>n\),
replace the first selected column by the smallest missing index.
The corresponding term on the right of~\eqref{eq:plucker}, with
\(v_a\) playing the role of the additional first column, must
vanish, since all terms are nonnegative and the multiplier is
strictly positive. The new span runs from 2 to \(N\). Replacing
instead the last selected column by the largest missing index
gives span 1 to \(N-1\). Induction covers every consecutive block.

In any refinement containing the original interval endpoints,
expand the original determinant by subdivision. Every term vanishes.
Choose the very first and very last subintervals in their respective
slots. The preceding argument now gives vanishing of all consecutive
determinants throughout the refinement, gaps included. Therefore
each \(n+1\) successive points lies in a hyperplane. Successive
blocks overlap in \(n\) affinely independent points by \(\EH\),
so their hyperplanes are identical. Adding any desired point to
the refinement proves the claim.
\end{proof}

We call a maximal nonempty closed interval of positive length
whose image lies in an affine hyperplane a \emph{flat interval}.
It cannot contain either endpoint by \(\EH\). Two such intervals
have disjoint interiors, since a nonempty open overlap determines
the hyperplane uniquely. There are at most countably many.

\begin{proposition}\label{prop:flat}
Under \(\PH,\WH\), every \(X_h\) is a point or a compact arc.
For a nontrivial arc there is a single flat interval \([u,v]\)
containing every interior cut throughout the arc. At its least
solution \(t_1=u\), and at its greatest solution \(t_n=v\).

If some ordered determinant vanishes, at least one such arc occurs.
All log ratios giving nontrivial arcs lie on at most countably
many parallel hyperplanes of the form
\(\sum_j\ell_j=\mathrm{constant}\).
\end{proposition}

\begin{proof}
By \eqref{eq:diff}, \(\rho_h\) is nondecreasing along \(Z_h\).
Two close distinct zeros give a vanishing determinant and hence
a common hyperplane for the entire interval swept out from the
first through the last cut. A finite subdivision of the zero
arc suffices to join its endpoints by such steps. At each junction
the \(n\) interior points are affinely independent, so the
hyperplane is unchanged.

If the first cut of the least solution were greater than \(u\),
one could go a little farther left on \(Z_h\) with all cuts still
in the interval. The determinant of their motions would vanish,
so~\eqref{eq:diff} would keep \(\rho_h\) zero there. This contradicts
minimality. The other endpoint is analogous. Conversely, a zero
determinant gives a flat interval by Lemma~\ref{lem:flat}. Choose
all the cuts strictly inside it and use their actual heights.
Both nearby directions on the projected arc keep the determinant
zero and hence give new solutions.

Write the hyperplane as \(L(F)=0\) with \(L\) affine. By \(\EH\)
its values at the endpoints do not vanish. Applying \(L\) to
the point relation~\eqref{eq:d} gives
\[
              h_n/h_0=(-1)^n L(F(a))/L(F(b)).
\]
Taking logarithms proves the assertion about the set of inputs.
\end{proof}

\begin{proposition}[Reversal]\label{prop:negative}
Under \(\PH\), if some \(D_F<0\), a nonempty open set of log
ratios has a solution in each of three disjoint open sets of cuts.
At least one fiber is disconnected.
\end{proposition}
\begin{proof}
Shrink the given intervals so they are separated and interior
with determinant still negative. Use arclength as parameter.
By Proposition~\ref{prop:length} the curve is rectifiable, and
its arclength parametrization is Lipschitz. Multilinearity gives
\[
       D_F(I_1,\ldots,I_n)
          =\int_{I_1\times\cdots\times I_n}
             \det[F'(t_1),\ldots,F'(t_n)]\,dt .
\]

Choose a configuration \(p\) with derivatives at all its cuts
and negative tangent determinant. Use its own height vector.
Then \(\rho_h(p)=0\). For candidates close to \(p\), the motion
determinant to or from \(p\) is negative by differentiability.
By~\eqref{eq:diff}, \(\rho_h\) is positive just to its left and
negative just to its right. The endpoint signs now give four
successive positions with signs \(-,+,-,+\). Thus the zero set
is disconnected.

These four strict signs persist for nearby heights by the joint
continuity in Theorem~\ref{th:arc}. Move the four tests slightly
into the interior if necessary, and open small root-free gaps
around the middle tests. The resulting three compact parameter
ranges have disjoint images on the original arc, as it is
injective. Uniform continuity keeps their images in disjoint
open neighborhoods for all sufficiently close heights.
\end{proof}

\begin{proof}[Conclusion of Theorems~\ref{th:main} and~\ref{th:class}]
Theorem~\ref{th:main} follows from Lemma~\ref{lem:proper} and
Theorems~\ref{th:separator} and~\ref{th:arc}. The strict case
of Theorem~\ref{th:class} is Lemma~\ref{lem:homeo} and
Theorem~\ref{th:mixedS}. The two preceding propositions exhaust
the other cases. In the reversal case global injectivity fails,
and so does local injectivity somewhere. Otherwise properness
would again give a one-sheeted covering. In the flat case local
injectivity fails along a nontrivial arc.

It remains to check the almost-everywhere assertion. With
arclength parameters the map \(\Phi\) is locally Lipschitz.
On a countable exhaustion by closed interior boxes, the
nondifferentiability set is null and so is its image. The image
of the differentiability set with zero Jacobian determinant is
null by the area formula \cite[Theorem 1]{area}. Thus for almost
every target all inverse points are differentiability points
with invertible differential. Each is isolated by the first-order
expansion, and there are finitely many by properness. Around
each such point a homotopy to the derivative gives local degree
equal to its determinant sign. Their sum is one by
Lemma~\ref{lem:proper}. This gives the odd cardinality.
\end{proof}

\section{Fixing some of the cuts}\label{sec:mixed}

We now return to mixed data for curves that may fail \(\SH\).
Recall that \(I\) indexes the unknown positions, for which the
corresponding log ratios are specified.

\begin{theorem}\label{th:pin}
For a curve satisfying \(\PH\), if either \(t_1\) or \(t_n\)
is prescribed, the mixed map \(\Phi_I\) is a homeomorphism.
If in addition \(\WH\) holds, the same is true as soon as
\emph{any} one position is prescribed. In these cases, increasing
any prescribed entries and decreasing none moves every free
position strictly to the right.

For arbitrary \(I\) under \(\PH\), every fiber is compact and
nonempty. Two distinct solutions are strictly ordered in all
free coordinates. If \(1,n\in I\), fix the prescribed positions
and all log ratios in \(I\) except \(\ell_1\). All remaining
candidates are a continuous graph over \(x=t_1\), on which
\(\ell_1\) has limits \(-\infty\) and \(+\infty\) at the left and
right endpoints of its domain.
\end{theorem}

\begin{proof}
Fix \(t_1=x\) and project modulo \(P=F(x)-F(a)\). The projected
curve restricted to \([x,b]\) satisfies \(\SH\) by
Lemma~\ref{lem:anchor}. Its heights are proportional to
\(h_1,\ldots,h_n\). Indeed the actual relation projects to
the unique relation in the quotient. Consequently the ratios
indexed \(2,\ldots,n\) are exactly those of this strict curve.
Theorem~\ref{th:mixedS} proves existence and uniqueness with
any additional positions prescribed. Joint continuity of the
inverse, allowing \(x\) to vary, follows by invariance of domain.
For a small increase of \(x\), holding all other positions fixed
strictly lowers their ratios by Lemma~\ref{lem:forward}.
Restoring the prescribed ratios at the new \(x\) moves every
remaining free position strictly to the right by the strict
comparison theorem in the quotient.

By finite subdivision of a segment of legal data this comparison
extends to simultaneous nondecreasing changes. Reflection handles
the final cut, reversing both position order and the signs of
the reversed log ratios.

If \(1,n\in I\), \(x\) varies from \(a\) to the first fixed
position on its right, or to \(b\) when no positions are fixed.
Every other free cut is a strictly increasing continuous function
of \(x\). For the limits, normalize heights to have sum one.
In the initial block all heights except \(h_0\) are mutually
comparable. All other blocks have fixed positive length, with
comparable heights inside each. As \(x\downarrow a\), at least
one piece after the first survives in the initial block.
By the boundary argument of Lemma~\ref{lem:proper} only \(h_0\)
can retain positive mass. In the other limit the first piece
survives, so \(h_0\to0\) and the other pieces of its block
retain all the mass. This proves the limits for \(\ell_1\)
and gives the ordering assertion.

For the remaining statement under \(\WH\), we need a comparison
between \emph{different} complete height vectors. After rescaling
to \([0,1]\), consider the Bernstein approximants
\[
     F_m(t)=\sum_{j=0}^m F(j/m)\binom mj t^j(1-t)^{m-j}.
\]
Their derivatives are sums of the \(m\) consecutive grid increments
with coefficients \(m\) times the Bernstein polynomials of degree
\(m-1\). Every ordered maximal minor of the grid increments is
nonnegative, with at least one positive for \(m\ge n\) by \(\EH\).
All ordered maximal minors of the Bernstein evaluation matrix
at \(n\) distinct ordered interior points are positive. Factoring
out positive terms gives generalized Vandermonde determinants
in \(t/(1-t)\). Nonvanishing follows by induction using Rolle's
theorem after removing the lowest power, and the sign by sending
the smallest variable to zero after the same division.
Cauchy--Binet and integration give \(\SH\) for \(F_m\).

If \(\Phi(u)>\Phi(t)\) strictly in every entry, uniform convergence
gives the strict inequalities at the same cuts for large \(m\).
Thus \(u>t\) in every position by Lemma~\ref{lem:inverse}
applied to the approximants. If only one or more ratio inequalities
are strict, move one corresponding cut of \(u\) slightly to the
left. Its own ratio remains strictly larger, and every other one
increases by Lemma~\ref{lem:forward}. This proves the comparison
for all nontrivial ordered pairs of complete data.

Apply the componentwise minimum argument of
Theorem~\ref{th:mixedS}. If the minimum actually changes \(t\),
at any fixed position its log ratio strictly increases. Thus
the complete data of this minimum dominate those of \(t\)
with a strict change. The preceding comparison is impossible
since the fixed cut is unchanged. This gives the mixed assertion
as in the strict case, using Lemma~\ref{lem:proper}.
\end{proof}

\begin{corollary}\label{cor:perturb}
If a target of a mixed map has a finite fiber of cardinality \(q\),
every neighborhood of that target contains an open set on which
all fibers have at least \(q\) points. The assertion holds also
when prescribed positions are kept fixed.
\end{corollary}
\begin{proof}
It suffices to consider \(1,n\in I\). Write the remaining equation
as \(\Psi(x,\eta)=c\), with \(c=\ell_1\) and \(\eta\) the other
data. Surround the \(q\) roots by disjoint closed intervals
with endpoint values different from \(c\). At least \(q\) of the
\(2q\) endpoint values are on one side of \(c\). Move \(c\)
slightly to that side. Each of those endpoints and its old
root give opposite signs, hence a new interior root in that
half-interval. All strict inequalities persist for nearby
\((c,\eta)\) by Theorem~\ref{th:pin}.
\end{proof}

Theorem~\ref{th:pin} cannot dispense with the outer-cut
requirement under \(\PH\) alone. Section~\ref{sec:example} gives
a three-dimensional example with three regular solutions for
a prescribed middle cut and the two remaining ratios.

\section{The quasianalytic side}\label{sec:qa}

Take a positive sequence \(m_j\) with nondecreasing successive
ratios. Multiplying by \(A B^j\), we may assume \(m_0=1\)
and \(m_j\) nondecreasing. We use the convention
\[
    \abs{\partial^\alpha f(x)}
        \le C R^{|\alpha|}\,|\alpha|!\,m_{|\alpha|}
\]
on each compact subdomain. The Denjoy--Carleman theorem says that
\(\Cs_m\) is quasianalytic exactly for
\(\sum_{j\ge0}m_j/((j+1)m_{j+1})=\infty\).
We assume this divergence in this section.

We will use Taylor division and the implicit function theorem.
To cover sequences without a differentiation bound, take the
union of the classes for \(m^{+q}_j=m_{j+q}\), over finite
\(q\ge0\), and take the corresponding local sheaf. Each shift
is log-convex and quasianalytic, since the criterion dominates
the corresponding tail of the original series. Finitely many
germs belong to one common shift class. Composition and local
inverse work there, and differentiation or division by a
coordinate uses at most one further shift. This is the device
of Bierstone and Milman \cite[Sections 2--4, especially (4.1)]{BM}.
We use only this local calculus and the one-variable identity
principle for finiteness at a fixed target.

\subsection{Stationary parameters on the projected arc}

Suppose all coordinates are in \(\Cs_m\) in the open interval.
Take any interior point \(p\in Z_h\). Locally write
\begin{equation}\label{eq:jet}
        F(p_j+u_j)-F(p_j)=u_j^{r_j}W_j(u_j),
                          \qquad W_j(0)\ne0.
\end{equation}
The positive orders \(r_j\) are finite, since otherwise the
curve would be locally constant. They are odd. For an even
order the two increasing one-sided chords would have opposite
limiting directions. After projection, fixing \(n-2\) other
distinct interior points contradicts Lemma~\ref{lem:directions}.

Let \(M_j(u)\) be the ordered maximal minor of the projected
\(W_i(u_i)\) omitting \(j\). It is positive at zero by that
lemma. In a neighborhood put \(c_j(u)=M_j(u)/|d_j|\).
The projected equation is now equivalent to
\[
            u_j^{r_j}=\lambda c_j(u)\quad(1\le j\le n)
\]
for a common real \(\lambda\). Let \(r\) be the least common
multiple of the \(r_j\), still odd. Set \(\lambda=s^r\) and solve
\begin{equation}\label{eq:root}
             u_j=s^{r/r_j} c_j(u)^{1/r_j}.
\end{equation}
Only positive functions are subjected to fractional powers.
After moving all terms to the left, the Jacobian in \(u\) at
zero is the identity. The implicit solution \(u(s)\) belongs
to the local quasianalytic system. Each nearby candidate arises
in this way, since \(\lambda\) is uniquely determined by any
one equation and tends to zero with \(u\). The parametrization
is one-to-one and respects the order. Expansion along the
last row gives the exact formula
\begin{equation}\label{eq:residual}
 \rho_h(p+u(s))-\rho_h(p)
    =s^r\det[W_1(u_1(s)),\ldots,W_n(u_n(s))].
\end{equation}

A level of \(\rho_h\) accumulating at an interior point forces
all derivatives of the scalar difference to vanish there by
repeated Rolle's theorem in this parameter. The difference
vanishes locally by quasianalyticity. The set of points in the
interior of the arc where this holds locally is open and closed
there, so the level would contain both endpoints by continuity,
contrary to their signs. Even a level through a boundary point
cannot accumulate at that boundary point. For a short motion
from or to the endpoint of \(Z_h\), one of the intervals
in~\eqref{eq:diff} touches an endpoint of the original curve.
Lemma~\ref{lem:anchor} gives strict increase from or to that
endpoint. Thus every level is finite on the compact arc.

At level zero each root has finite order in~\eqref{eq:root}.
A root changes sign precisely at odd order, so the sum of the
orders is odd.

The parameter need not be an immersion. For example, let
\(0<c<d<1\),
\[
   g(t)=\int_0^t(x-c)^2(x-d)^4\,dx,\qquad F=(g^2,-g).
\]
This curve has \(\SH\). At the cuts \(c,d\) with their actual
heights the orders in~\eqref{eq:jet} are \(3,5\), and the two
cut displacements have orders \(5,3\) in~\eqref{eq:root}.
The relation \(3\operatorname{ord}u_1=5\operatorname{ord}u_2\)
excludes an immersed analytic chart at this point.

\subsection{Finite fibers with positions prescribed}

\begin{theorem}\label{th:qamixed}
Under the same interior quasianalyticity assumption,
every fiber of every \(\Phi_I\) is finite.
\end{theorem}
\begin{proof}
We need only consider \(1,n\in I\). Use the candidates of
Theorem~\ref{th:pin}, with all data prescribed except \(\ell_1\).
Fix a candidate \(p\), put \(J=I\setminus\{1\}\) and use \(u_j\)
for the displacement of cut \(j\), zero for \(j\notin I\).
For \(i\in J\) put
\[
       b_i(u_1)=\ell_i(p_1+u_1,p_2,\ldots,p_n)-\ell_i(p).
\]
This function is strictly decreasing by Lemma~\ref{lem:forward}.
Its first nonzero term has odd order \(s_i\) and negative
coefficient. Set \(s=\min_{i\in J}s_i\).

For \(j\in J\) take the expansions~\eqref{eq:jet}.
The equations for the ratios in \(J\) can be written
\begin{equation}\label{eq:mixedexp}
       0=b_i(u_1)+\sum_{j\in J} A_{ij}(u)\,u_j^{r_j},
                                       \qquad i\in J .
\end{equation}
To obtain \(A\), vary the remaining cuts one at a time and
divide each difference by \(u_j^{r_j}\). The logarithms of
the positive ratios are analytic functions of the evaluation
vectors near this configuration, so the quotients extend in
the local quasianalytic system.

We claim that \(A(0)^{-1}\) is strictly positive. Project
modulo \(P=F(p_1)-F(a)\) and use the strict curve on \([p_1,b]\).
For a later cut \(p_j\) the projected \(W_j(0)\) is nonzero.
If \(W_j(0)=cP\), following the cut by \(n-1\) increments
ending at \(b\) gives \(c\ge0\). Preceding the cut by
\(F(y)-F(a)\), where \(p_1<y<p_j\), and adding \(n-2\) later
increments gives \(c\le0\). Indeed in the latter determinant
subtract \(P\) from \(F(y)-F(a)\) and move \(P\) to the front.
This contradicts~\eqref{eq:jet}.
The projected vectors are thus positive multiples of limiting
directions of the strict projected curve. In the differential
calculation of Proposition~\ref{prop:jac}, only the signs of
determinants with these directions and interval increments were
used. These are strict by Lemma~\ref{lem:directions}. More
explicitly, the full inverse has positive entries by the tail
sums in~\eqref{eq:signs}. For off-diagonal entries take the limit of forward differences
divided by positive one-sided powers, giving nonpositivity.
The column replacements in Proposition~\ref{prop:jac} have
nonzero determinant by the mixed direction lemma. Thus all
off-diagonal entries are strictly negative. The matrix \(A(0)\) is the principal block
on \(J\) of this forward matrix. The scaling argument in
Proposition~\ref{prop:jac} proves the claim.

Solving~\eqref{eq:mixedexp} for the powers gives
\[
                u_j^{r_j}=u_1^s a_j(u),\qquad a_j(0)>0,
\]
since the vector of leading coefficients of \(-b/u_1^s\)
is nonnegative and nonzero. With \(L\) the least common multiple
of \(r_j\) for \(j\in J\), substitute
\[
       u_1=\tau^L,\qquad
       u_j=\tau^{sL/r_j}a_j(u)^{1/r_j} \quad(j\in J).
\]

As before this gives a local quasianalytic parameter. Accumulation
of roots would force \(\ell_1\) to be constant on the entire
candidate graph, contradicting its two infinite limits.
Compactness of the fiber completes the proof.
\end{proof}

\subsection{Uniform and degree bounds}

When the curve extends across the endpoints in the quasianalytic
class, all mixed fibers have uniformly bounded cardinality for
this fixed curve. Indeed the restricted functions on a box are
definable in the o-minimal structure of the local quasianalytic
system. We use the o-minimality theorem for restricted quasianalytic
functions in the form recalled in \cite[pp.~1--3]{Nowak} and
\cite[Sections 4--5]{Wilkie}. Use positive ratios in place of
their logarithms. The family is defined by order inequalities,
the prescribed positions and the equations
\(\De_i-r_i\De_{i-1}=0\) for the given ratios \(r_i\).
Uniform finiteness for definable families applies, and there are
finitely many index sets. For the real analytic case this also
follows from the component bound for relatively compact subanalytic
families \cite[Theorem 3.14]{subanalytic}, using bounded ratio
coordinates \(r_i/(1+r_i)\). With only interior regularity the
same argument works over compact subsets of the target by
Lemma~\ref{lem:proper}.

\begin{corollary}\label{cor:bezout}
For a polynomial curve whose coordinate degrees are at most \(d\),
every complete-height fiber has cardinality at most the largest
odd integer no greater than \(d!/(d-n)!\).
\end{corollary}
\begin{proof}
The coordinates are independent modulo constants by \(\EH\).
By an invertible linear change choose distinct positive degrees
\(e_1<\cdots<e_n\le d\). By Corollary~\ref{cor:perturb} and the
almost-everywhere assertion of Theorem~\ref{th:class}, we may
count a nearby regular fiber with at least as many points.
Equivalently use Sard's theorem in the original polynomial
parameters, then degree one. Every solution there is a nonsingular
isolated complex root of the \(n\) polynomial equations
\(R_F(t,h)=0\), since the height derivative in the balance
equation is invertible.

B\'ezout's bound for isolated solutions gives at most
\(\prod_i e_i\le d!/(d-n)!\). One can also perturb the complex
equations to a generic complete intersection, retaining one root
near each simple solution. The regular real count is odd. Passing
to a regular target first avoids treating an isolated real
singularity as an isolated complex point.
\end{proof}

\section{Prescribing the entire solution set}\label{sec:real}

We now prove the other direction of Theorem~\ref{th:regular}.
We work on \([0,1]\), with \(n\ge2\) and arbitrary fixed heights
\(h_0=1,\ h_i>0\). We leave all coordinates except the last one
unchanged throughout. Write
\[
           Y(t)=(t,t^2,\ldots,t^{n-1}),\qquad F=(Y,f).
\]
The projected arc \(Z_h\) is therefore independent of the
function to be constructed. Write it as \(T(x)\) with
\(T_1(x)=x\). In its interior all \(T_j\) are real analytic,
with \(T_j'>0\). Indeed the matrix of derivatives of the projected
equations is \((k d_j t_j^{k-1})_{k,j}\), with any one column
deletable to give an invertible matrix. The alternating cofactor
signs of the Vandermonde matrix cancel those of \(d_j\).

\subsection{Flat functions in the chosen class}

Assume \(S_m<\infty\). There exists a nonzero flat germ at 0
in \(\Cs_m\) by the Denjoy--Carleman theorem. By reflection
choose a representative \(u\) which is nonzero somewhere
in every sufficiently short right neighborhood. Define
\[
      H(t)=\int_0^t u(v)^2\,dv\quad(t>0),\qquad H(t)=0\quad(t\le0).
\]
Use a fixed dilation of the germ so that \(H\) is defined on
a neighborhood of all differences used below. This function is
flat at zero and positive for every positive argument used.
Products and primitives remain in the class by log convexity and
the normalization \(m_0=1,\ m_j\) nondecreasing. More explicitly,
\(m_i m_{k-i}\le m_k\) controls Leibniz's formula, and integrating
uses the derivative bound one order lower.

\begin{lemma}\label{lem:gaps}
Given a closed interval \([L,R]\), a nonempty compact
\(K\subset(L,R)\), and a sign on each component of
\((L,R)\setminus K\), there is a function of class \(\Cs_m\)
with these strict signs, zero on \(K\) and outside \((L,R)\).
\end{lemma}
\begin{proof}
On each component \((c,d)\) use the assigned sign times
\(H(x-c)H(d-x)\). Use zero elsewhere. Translations provide
a common derivative bound for all components, however short.
For a point in the zero set, the distance from a nearby point
of a component to its nearer endpoint is at most its distance
to that zero. Every term in a fixed derivative of the product
contains a flat factor at the nearer endpoint. It therefore
decays uniformly faster than any fixed power of that distance.
Induction by difference quotients gives the smooth extensions
of all derivatives by zero and the common bound proves class
membership.
\end{proof}

\subsection{A margin uniform in all partitions}

Write \(A\) for the \(n\)-fold primitive of \(H\) with zero data
at zero. For \(0<u<v<1\) put
\begin{equation}\label{eq:baseflat}
 f_{u,v}(t)=(-1)^n h_n\frac{A(u-t)}{A(u)}
                       +\frac{A(t-v)}{A(1-v)} .
\end{equation}
Its endpoint terms in~\eqref{eq:d} cancel. It vanishes on
\([u,v]\), with \(f_{u,v}^{(n)}\ge0\) and strict inequality off that
interval. Consequently \(\WH\) holds. In addition \(\PH\) holds with a margin uniform in all
partitions for perturbations of the last coordinate.
To see this, choose \(0<\delta<1/2\) and \(\mu>0\) such that
\(f_{u,v}^{(n)}\ge\mu\) on both outer intervals of length \(\delta\).

In~\eqref{eq:L},
\[
       L(t)/t^n\ge\mu\delta^n/n,\qquad
       J(t)/(1-t)^n\ge\mu\delta^n/n .
\]
Both quotients change by at most \(\norm{g^{(n)}}_\infty/n\)
when adding \(g\). This proves the margin by the graph test.
It is specific to the choice of base curve. For instance, the
strict example with last coordinate \(t^{n+1}\) loses \(\PH\)
under the arbitrarily small perturbation \(-\eps t^n\), as
one sees near zero.

\subsection{An intervention on just one band}

Choose a small interval \(I=[L,R]\) in the interior of the range
of the first cut such that the bands \(T_j(I)\) are disjoint
and strictly interior. Such intervals exist around every interior
candidate. Fix \(L<u<w<R\) and put \(v=T_n(w)\).
The scalar \(R_{f_{u,v}}(T(x),h)\) vanishes throughout \([u,w]\).
To its left in \(I\) only the first cut contributes, with sign
\((-1)^n\). To its right only the final cut contributes, with
sign \((-1)^{n-1}\).

At \(L,R\) the signs are strict. Monotonicity of the signed
residual on \(Z_h\), by \(\WH\) and~\eqref{eq:diff}, therefore
bounds its absolute value away from zero outside \(T((L,R))\).
This exclusion persists under sufficiently small uniform
perturbations of the last coordinate.
Map the desired nonempty compact set into the \emph{interior}
of this zero interval by a positive affine transformation, and
call its image \(K_0\). Apply Lemma~\ref{lem:gaps} on \([L,R]\)
with this set, using the signs just computed on the two exterior
components and any signs on the others. Denote the function
by \(b_0\). Set
\[
                    f=f_{u,v}+\eps b_0
\]
with \(\eps>0\) small enough for both margins. For \(x\in I\)
the change in the last equation is \emph{exactly}
\(d_1\eps b_0(x)\) because all other bands avoid the support.
Here \(d_1>0\). The exterior signs agree, and on the old zero
interval only \(K_0\) survives. Thus
\[
                       X_h=\{T(x):x\in K_0\}.
\]
The support extends on both sides of the old zero interval.
Truncating it strictly inside that interval would leave spurious
solutions at both ends. This proves the compact-set assertion
in every nonquasianalytic class of the stated type, in particular
every Gevrey class of order greater than one.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{bands.pdf}
\caption{One-coordinate construction for the projected arc of
Example~\ref{ex:cubic}. Changing \(f\) only in the first band
changes its residual there by \(d_1\) times the perturbation.
The displayed target set consists of a closed interval and
two isolated points.}
\label{fig:bands}
\end{figure}

\subsection{Polynomial realization with multiplicities}

For \(K_0=\{x_1,\ldots,x_q\}\) prescribe positive integers
\(\nu_i\) with odd sum. In the preceding argument use
\[
       b_0(x)=(-1)^{n-1} H(x-L)H(R-x)
                          \prod_{i=1}^q (x-x_i)^{\nu_i}
\]
inside \(I\), extended by zero. Both exterior signs are correct,
and the scalar residual has the exact orders \(\nu_i\).
To realize just the set, choose all orders one for odd \(q\),
or choose one order two and the other orders one for even \(q\).

Put \(r=\max(n,\nu_1,\ldots,\nu_q)\). Approximate the new \(f\)
in \(C^r\) by polynomials, using uniform polynomial approximation
of its \(r\)-th derivative followed by integration. Correct each
approximant by Hermite interpolation, fixing the endpoint values
and the jets through order \(\nu_i\) at all \(T_j(x_i)\).
These nodes are distinct by strict increase and separation of
the bands. The correction tends to zero in \(C^r\), being a
combination of fixed basis polynomials with coefficients tending
to zero.

The residuals on \(I\) converge in \(C^r\), with the specified
jets unchanged. On small disjoint neighborhoods of the \(x_i\)
their derivatives of order \(\nu_i\) retain a strict sign.
Taylor's formula with integral remainder rules out any other
zero in each such neighborhood. On the remaining compact set
the old residual was bounded away from zero, and both the
external exclusion and the endpoint margin persist. A single
polynomial therefore realizes the set with the prescribed
orders. Conversely for these graph curves the endpoint signs
force an odd sum whenever all zeros have finite order in the
first cut. Together with Section~\ref{sec:qa} this completes
the proof of Theorem~\ref{th:regular}.

\section{One curve with unbounded finite counts}\label{sec:unbounded}

The uniform bound in Section~\ref{sec:qa} uses regularity
at the endpoints. We give a fixed curve in each dimension
showing that this hypothesis has content, even for curves that
are \(C^\infty\) on the closed interval.

\begin{theorem}\label{th:unbounded}
For each \(n\ge2\) there is a single curve satisfying \(\PH\)
on \([0,1]\), real analytic except at 0 and smooth everywhere,
such that every \(X_h\) is finite but for every \(M\) some
nonempty open set of heights gives at least \(M\) solutions
per input.
\end{theorem}

\begin{proof}
Let \(k=n-1\), \(\epsilon=2^{-k-4}\), \(E(t)=\exp(-1/t)\)
for \(t>0\), and
\[
     g(t)=E(t)(1+\epsilon\sin(t^{-2})),\qquad f^{(k)}=g .
\]
Use zero data at 0 and extend by zero on the negative half-line.
Take \(F=(t,\ldots,t^k,f)\). The curve has the claimed regularity.

\paragraph{Endpoint signs.}
We check~\eqref{eq:L}. Since \(E'=E/t^2\), integration by parts
gives
\[
      (k+1)\int_0^t z^{k-1}E(z)\,dz\le t^k E(t),\qquad t\le1.
\]
Consequently
\[
   \int_0^t z^k g'(z)\,dz
     \ge \frac{1-(2k+1)\epsilon}{k+1}t^k E(t)>0 .
\]
For the other sign \(g'>0\) on \([1/4,1]\), since
\(1-\epsilon-2\epsilon/t>0\) there. For \(t<1/4\), integrating
by parts reduces the claim to comparing \(g(t)\) to the mean
of \(g\) on \([t,1]\) with density
\(k(1-z)^{k-1}/(1-t)^k\).

The mean is at least
\((1-\epsilon)(1+(e^2-1)2^{-k})E(t)>(1+\epsilon)E(t)\)
by restricting the improvement over \(E(t)\) to \([1/2,1]\).
This proves \(\PH\).

\paragraph{A cluster of moving cuts.}
Fix a small \(r>0\), and put
\[
 c=\epsilon/8,\qquad I_r=[r,r+cr^2],\qquad
 h_n=\frac{r^k E(r)}{k!\,f(1)}.
\]
For a second small parameter \(\delta>0\), use temporary nodes
\(p_j=r+(j-1)\delta\), \(1\le j\le n\).
With their Lagrange polynomials \(L_j\), define
\[
   d_j=L_j(0)-(-1)^n h_n L_j(1),\qquad
   h_i=(-1)^{i-1}\left(\sum_{j=1}^i d_j-1\right),\quad 1\le i<n .
\]
The constant interpolation identity gives consistency with
\eqref{eq:d} for \(h_0=1\) and the chosen \(h_n\). Write
\(A(x)=x^k+h_n(1-x)^k\). Directly from the Lagrange formula
and the alternating partial binomial sums,
\[
   \delta^k d_j\longrightarrow
          \frac{(-1)^{j-1}A(r)}{(j-1)!(n-j)!},\qquad
   \delta^k h_i\longrightarrow
          \frac{A(r)}{k!}\binom{k-1}{i-1}>0 .
\]
In particular all heights are positive for small \(\delta\).
For the chosen \(r,\delta\) we now keep all of them fixed.

Put \(t_j=x+\delta y_j\), \(y_1=0\). In the basis of powers
centered at \(x\), the projected equations become
\begin{equation}\label{eq:spread}
 \sum_{j=1}^n (\delta^k d_j)y_j^l=
    \delta^{k-l}\big((-x)^l-(-1)^n h_n(1-x)^l\big),
        \qquad 1\le l\le k .
\end{equation}

At \(\delta=0\) the system has the solution
\(y_j^0=(j-1)(A(x)/A(r))^{1/k}\), by the binomial difference
identity. The Jacobian in \(y_2,\ldots,y_n\) is an invertible
Vandermonde matrix up to nonzero row and column factors.
The coefficients extend smoothly to zero. By the implicit
function theorem on the compact graph over \(I_r\), a common
small \(\delta\) gives a continuous branch tending uniformly
to \(y^0\). The cuts are strictly ordered and tend uniformly
to \(x\) as \(\delta\to0\).

\paragraph{Oscillating signs.}
Let \(T_x\) denote the Taylor polynomial of \(f\) at \(x\)
of degree \(k\). The balance on every polynomial of degree
at most \(k\) follows from~\eqref{eq:spread} and the constant
identity. Since \(d_j=O_r(\delta^{-k})\), Taylor expansion gives
\[
 R_f(t,h)=T_x(0)-f(0)-(-1)^n h_n\big(T_x(1)-f(1)\big)
                         +O_r(\delta).
\]
Call the expression preceding the error \(R_*(x)\).
For \(0\le j<k\), integration and
\(E(u)\le E(x)\exp(-(x-u)/x^2)\) for \(0<u\le x\) give
\[
    \abs{f^{(j)}(x)}\le(1+\epsilon)x^{2(k-j)} E(x).
\]
Thus \(T_x(0)=(-1)^k x^k g(x)/k!+O_k(x^{k+1}E(x))\)
and \(T_x(1)=O_k(E(x))\). Uniformly on \(I_r\),
\[
  \frac{(-1)^k k!}{r^k E(r)}R_*(x)=
   \left(\frac{x}{r}\right)^k\frac{E(x)}{E(r)}
           (1+\epsilon\sin(x^{-2}))-1+O_k(r).
\]
The first factor tends to one, the second lies in \([1,e^c]\),
and \(e^c(1-\epsilon)<1\).

The phase traverses length asymptotic to \(2c/r\).
First choose \(r\) small enough for as many strict sign changes
as desired at successive extrema of the sine. Then choose
\(\delta\) sufficiently small to retain these signs in the
actual residual. Each consecutive pair produces a solution for
the same heights. Joint continuity on the projected arc preserves
the strict signs for nearby heights. All fibers are finite by
Section~\ref{sec:qa}. The underlying curve was fixed before
either parameter was chosen.
\end{proof}

\section{Different weights on different pieces}\label{sec:weights}

There is an intrinsic interpretation of \(\WH\) that uses
reweighting. Allow each moving piece to have its own positive
continuous function \(w_i\) on \([a,b]\). Define
\begin{equation}\label{eq:weighted}
          B_i^w(t)=\int_{t_i}^{t_{i+1}} w_i(u)\,dF(u).
\end{equation}
These are vector Stieltjes integrals, well defined by
Proposition~\ref{prop:length}. Define the weighted minors, heights
and ratios by replacing \(B_i\) by \(B_i^w\) in the original
definitions. The projected equations use \(dY\) in place of
\(dF\).

\begin{theorem}\label{th:weights}
Assume \(\PH\). The following are equivalent.
\begin{enumerate}
\item \(\WH\) holds.
\item The minors in \(\PH\) remain positive for all common
positive continuous weights \(w_0=\cdots=w_n\).
\item They remain positive for every independent choice of
the \(w_i\).
\end{enumerate}
Under these conditions the projected candidates again form
one increasing arc, and every weighted fiber is connected.
Under \(\SH\) all weighted maps, including the mixed maps, are
homeomorphisms onto the same data spaces as before, with the
same strict comparisons.
\end{theorem}
\begin{proof}
By expansion in step approximations, the determinant of weighted
increments on ordered intervals is nonnegative under \(\WH\).
It is at least the original determinant times the product of
the minima of the respective weights. Indeed split off the
minima and expand by multilinearity. This proves (1) implies (3).
Clearly (3) implies (2). If \(D_F<0\) on some list, shrink
the intervals slightly to make them separated and interior.
Place one in each of the first \(n\) pieces of a partition,
leaving a nonempty last piece. Use a common weight approaching
the indicator of their union, with positive floors tending to
zero. The vector measure has no atoms, so the minor omitting
the last piece tends to this negative determinant. This
contradicts (2).

For a motion of cut \(j\), the exact change at fixed heights
is the integral over the motion interval, with its direction,
of
\begin{equation}\label{eq:motionw}
 (-1)^{j-1}(h_{j-1}w_{j-1}+h_j w_j)\,dF .
\end{equation}
For fixed heights the residual is a sum of single-cut
contributions and constant endpoint terms, by additivity of the
integral. All coefficients in a short motion have strict signs. Under \(\SH\) the full weighted map is locally injective
by the same separated-interval proof as Lemma~\ref{lem:homeo}.
The boundary proof of Lemma~\ref{lem:proper} holds for all mixed
maps under \(\WH,\PH\). Indeed the surviving weighted columns
of a full partition with at most \(n\) pieces are independent,
by subdividing to \(n\) pieces with the same weights and using
the determinant bound above. Hence the full weighted map for
a strict curve is a homeomorphism by the covering argument.
In dimension one for an increasing curve the same assertion
follows by the ratio of the weighted prefix and suffix.

Apply this strict result in dimension \(n-1\) to \(Y\) to
identify both boundary candidates. Equation~\eqref{eq:motionw}
also gives local uniqueness with one cut prescribed in the
projected equation, and strict simultaneous motion. In the proof
of Theorem~\ref{th:arc} take the motion increments with weights
\((h_{j-1}w_{j-1}+h_jw_j)/(h_{j-1}+h_j)\). Formula~\eqref{eq:diff}
then holds with these increments. Their determinants are
nonnegative under \(\WH\), proving connectedness.

We detail the order assertions under \(\SH\), since independent
weights prevent a direct repetition of the two-row kernel proof.
Use arclength as parameter. At a differentiability point of
\(F\) the derivative of a weighted primitive is \(w(s)F'(s)\).
Indeed the norm of the error on replacing the weight over a
short increment by its value at \(s\) is bounded by the parameter
length times the oscillation of \(w\) there. At a differentiability point of
\(F\) of unit speed, move \(t_j\). In the calculation of
Proposition~\ref{prop:jac} the tangent column is multiplied by
\(h_{j-1}w_{j-1}(t_j)+h_jw_j(t_j)>0\) with sign
\((-1)^{j-1}\). Every replacement determinant needed for
a partial derivative is nonzero. Indeed the tangent together
with the remaining \(n-1\) increments has the strict ordered
sign by Lemma~\ref{lem:directions} and the lower bound for
weighted integrals.

For the last bound keep the limiting direction fixed and
expand only the ordinary interval columns. Deform all weights to one through positive continuous weights.
The derivative sign cannot change. At unit weights it has the
sign of Lemma~\ref{lem:forward}, since the same replacement
determinant proves nonvanishing even if only this one cut has a
derivative. Local absolute continuity along the moving cut now
gives strict forward comparison.

For inverse comparison take nearby configurations \(t,u\).
Use the old weighted columns in~\eqref{eq:rows} and take \(V_j\)
to be the ordered motion increment weighted by
\[
    \frac{h_{j-1}(u) w_{j-1}+h_j(u) w_j}
         {h_{j-1}(u)+h_j(u)} .
\]
For a stationary cut use any limiting direction there.
Equations~\eqref{eq:rows} and~\eqref{eq:motion} are then
unchanged. To justify the signs in~\eqref{eq:signs}, work near a
fixed interior configuration. Divide each moving column by
its motion length. In any convergent subsequence as the two
configurations approach the fixed one, these columns limit
to positive multiples of limiting directions. This follows
from continuity of the weights and the chord bound in
Proposition~\ref{prop:length}. Stationary choices have the
same property by a diagonal sequence of short chords.
The signs for every replacement determinant in the limit are
strict by Lemma~\ref{lem:directions}, including a weighted
interval sharing an endpoint with a direction. The required
signs therefore hold in a neighborhood. The segment argument
of Lemma~\ref{lem:inverse} and the minimum argument of
Theorem~\ref{th:mixedS} now apply.
\end{proof}

\section{Several targets on one curve}\label{sec:multiple}

In Theorem~\ref{th:regular} the curve may depend on the target.
Two simultaneous variants illustrate how much of this freedom
can be removed. All heights are normalized at index zero.

\begin{theorem}\label{th:multi}
Let \(h^\alpha\) range over a finite list of distinct height
vectors. Assign to each a nonempty compact set \(K_\alpha\subset\R\).
A single graph \(F=(t,\ldots,t^{n-1},f)\) satisfying \(\PH\)
can realize the respective first-cut sets as positive affine
images of the \(K_\alpha\) in either of the following cases.
\begin{enumerate}
\item The last entries \(h_n^\alpha\) are all equal. The assertion
also holds on a neighborhood of this list in the space of
distinct normalized lists. For each fixed class the neighborhood
can be chosen before the compact sets. The function and rescalings
can depend on both the perturbed list and the sets.
\item \(n=2\), without any restriction on the last entries.
\end{enumerate}
One may use any of the nonquasianalytic classes of
Theorem~\ref{th:regular}. For finite sets, a single polynomial
suffices with multiplicities of odd sum at each target.
\end{theorem}
\begin{proof}
Write \(R_\alpha(g,t)=R_g(t,h^\alpha)\) and use \(T^\alpha\)
for the projected arc, as in Section~\ref{sec:real}.
First choose a polynomial \(g\) arbitrarily close to \(t^n\)
in \(C^n\), with \(g^{(n)}>0\), so that the unique solutions
\(p^\alpha\) for \((Y,g)\) have all cuts distinct even across
different targets. To justify this, perturb the last coordinate
of the moment curve by \(\epsilon P\). At zero the velocity
of each cut in a solution is a nonzero multiple of
\(R_\alpha(P,p^\alpha)\), by the last-row cofactors of the
moment Jacobian. The same cut position may belong to two
different configurations. Those configurations have different
sets of cuts by uniqueness of the heights for a given partition.
Taking \(P\) equal to 1 at a cut belonging to just the first
configuration, and 0 at all other cuts and endpoints, separates
the two velocities.

Avoid the finitely many proper linear hyperplanes of equal
velocities in the interpolation space. This proves the
separation assertion.

Take small closed intervals \(I_\alpha\) around
\(x_\alpha=p^\alpha_1\) whose bands
\(T^\alpha_j(I_\alpha)\) are all mutually disjoint. The functions
\(G_\alpha(x)=R_\alpha(g,T^\alpha(x))\) have a simple zero
at \(x_\alpha\), with left and right signs \((-1)^n\) and
\((-1)^{n-1}\). This follows from the derivative version of
\eqref{eq:diff}, since the tangent determinant is strictly
positive, or directly by expansion along the final row.

\paragraph{A common final height.}
Use \(f_0=f_{u,v}\) of~\eqref{eq:baseflat} with that final
height, and with every band strictly inside \((u,v)\).
On each projected arc the signed residual of \(f_0\)
is nondecreasing and zero throughout \(I_\alpha\).
The signed residual of \(g\) is strictly increasing and vanishes
at the center. Hence, for \(\tau>0\),
\begin{equation}\label{eq:multisign}
   |R_\alpha(f_0+\tau g,t)|\ge \tau |R_\alpha(g,t)|,
                                    \qquad t\in Z_{h^\alpha}.
\end{equation}
The right side is at least \(\tau c\) for a common \(c>0\)
outside fixed small neighborhoods of the centers, chosen so that
their intersections with the respective arcs are inside
\(T^\alpha(\operatorname{int} I_\alpha)\).

Within each \(I_\alpha\) take a small support interval of
radius \(\eta_\alpha\) centered at \(x_\alpha\), with smooth
cutoff \(\chi_\alpha\) equal to one in the middle third.
Use cutoffs from the chosen class, obtained by integrating
a product of two translated one-sided flat factors and
rescaling. Place an affine image of \(K_\alpha\) strictly
inside the middle third. Take \(P_\alpha\) with these zeros
and the required exterior signs throughout the support interval,
using Lemma~\ref{lem:gaps} on a slightly larger interval.

A positive scalar makes its \(C^n\) norm at most \(\eta_\alpha\).
In just the first bands add to \(g\) the sum of the functions
\[
     b_\alpha(x)=
        \frac{\chi_\alpha(x)}{d^\alpha_1}
          \big(P_\alpha(x)-G_\alpha(x)\big).
\]
The sum has sup norm \(O(\max_\alpha\eta_\alpha)\), independently
of the prescribed sets. Choose the radii small enough that its
contribution to any residual is less than \(c/4\).
For these fixed radii the \(C^n\) norm is bounded independently
of the sets. Thus we may choose \(\tau>0\) so small that
\(f=f_0+\tau(g+\sum_\alpha b_\alpha)\) has the required endpoint
margin. In \(I_\alpha\) the new residual is exactly
\[
     \tau\big((1-\chi_\alpha)G_\alpha+\chi_\alpha P_\alpha\big).
\]
The signs agree in the transition zones. Elsewhere
\eqref{eq:multisign} excludes additional roots, including
possible contributions from other first bands.

The same radii and \(\tau\) work after sufficiently small changes
of the height vectors. Indeed the projected graphs on the
fixed local intervals vary in \(C^n\) by the implicit function
theorem. Their bands remain disjoint. With \(A_\alpha\) denoting
the \emph{actual} local residual of \(f_0+\tau g\) at the
perturbed target, use the correction
\[
       \frac{\chi_\alpha}{\widehat d^\alpha_1}
                             (\tau P_\alpha-A_\alpha).
\]
Here the hat refers to the perturbed coefficient. These corrections
are uniformly close in \(C^n\) to \(\tau b_\alpha\) by the fixed
bounds on \(P_\alpha\). All bands stay in \((u,v)\). On the closed portions of
\(I_\alpha\) outside the open middle third of the support interval,
\(\tau G_\alpha\) is separated from zero. Thus \(A_\alpha\)
keeps its signs there for all sufficiently close height lists.
The corrected residual is
\((1-\chi_\alpha) A_\alpha+\tau\chi_\alpha P_\alpha\).
The two terms agree in sign wherever both are nonzero in
the transition zones. No uniform lower bound on \(|P_\alpha|\)
is needed. Away from the center neighborhoods, compactness
retains a lower bound of \(\tau c/2\) for the uncorrected
residual, while the sum of the corrections contributes less
than \(3\tau c/8\) after shrinking the neighborhood of the list.
These exterior and endpoint bounds are uniform over the sets.

\paragraph{Arbitrary planar targets.}
Subtract the endpoint chord from \(g\), so that \(g(0)=g(1)=0\)
and \(g<0\) inside. This preserves the balances and determinants.
A sufficient condition on a replacement \(f\) with the same
endpoints is
\begin{equation}\label{eq:planar}
           f(t)/t<f'(t)<-f(t)/(1-t)\qquad(0<t<1),
\end{equation}
by the endpoint slope test. The allowed open interval for \(g\)
contains both zero and \(g'(t)\). By continuity at the finitely
many cut positions, there is \(\eta>0\) such that near each
position
\[
       g(u)/t<\lambda g'(u)<-g(u)/(1-t)
                       \qquad(0\le\lambda\le1+\eta)
\]
for \(t,u\) in the same sufficiently small neighborhood.

Choose a smooth nondecreasing function \(\varphi\) equal to
zero on \([-\kappa,\kappa]\), equal to the identity outside
\((-1,1)\), strictly increasing off the central interval, with
\(0\le\varphi'\le1+\eta\). One construction starts with even
velocity zero on the central interval, one for \(|t|\ge2\kappa\),
and strictly positive in between. Add a bump on each of
\(1/2<|t|<3/4\) to make the integral on both half-intervals one.
Its size is \(O(\kappa)\), so small \(\kappa\) suffices. Integrate
from zero. All operations use the cutoffs described above.

Write \(T^\alpha_2(x)=A_\alpha x+B_\alpha\) in this paragraph,
where
\[
       A_\alpha=\frac{1+h_1^\alpha}{h_1^\alpha+h_2^\alpha},
       \qquad B_\alpha=\frac{h_2^\alpha}{h_1^\alpha+h_2^\alpha}.
\]
Keep the intervals \(I_\alpha\) fixed. Around
\(p^\alpha_1,p^\alpha_2\) take respective widths
\(s_\alpha,A_\alpha s_\alpha\). With \(p\) the relevant center
and \(w\) its width define
\[
          \theta(t)=p+w\varphi((t-p)/w)
\]
there, and use the identity elsewhere.

Replace only the last coordinate by \(g\circ\theta\).
Condition~\eqref{eq:planar} holds by construction. In the
fixed interval \(I_\alpha\)
\(\theta(T^\alpha_2(x))=T^\alpha_2(\theta(x))\)
by the exact ratio of the widths. Thus the residual there is
\(G_\alpha(\theta(x))\) and has a central interval of zeros.
The widths can be taken small enough for uniform closeness
to the original graph to exclude zeros outside the respective
fixed bands, simultaneously for all targets.

In each first band add a small signed gap function supported
strictly beyond the two ends of its zero interval, with desired
zero set strictly inside. The local residual changes only by
the positive first coefficient times that function. The
inequalities in~\eqref{eq:planar} have strict margins on the
affected compact sets, and the remaining contributions away
from the centers are uniformly small. This proves the planar
assertion.

For finite prescribed sets, in either construction use the
polynomial factors with assigned orders from
Section~\ref{sec:real}, and perform the jet correction there
simultaneously at all specified cuts. In the planar case the
endpoint inequalities persist on compact interior sets, and
the curve still agrees with \(g\) near 0 and 1 before the
approximation. Keeping its endpoint values and taking a
sufficiently close \(C^2\) approximation preserves strict
convexity near the ends, hence the near-end slope inequalities
there. The other slope at each end has a strict limiting margin
since \(g'(0)<0<g'(1)\). This completes the proof.
\end{proof}

The common-final-height construction uses one large flat
interval. Different final heights require different flats
if the entire curve is to retain \(\WH\) and each target has a
nontrivial arc. The arguments here leave open arbitrary
simultaneous lists in higher dimensions with only \(\PH\).

\section{Three solutions with a fixed middle cut}\label{sec:example}

Here is an explicit failure of the mixed inverse without either
an outer pin or weak orientation. We include an exact count.

\begin{proposition}
There is a \(C^1\) curve in \(\R^3\) satisfying \(\PH\) for which
\[
           (\ell_1,t_2,\ell_3)=(\log624,3/2,-\log624)
\]
has exactly three solutions. All are regular, and the count
persists on an open neighborhood of these data.
\end{proposition}
\begin{proof}
On \([0,3]\) put \(M=450,\ c=1/10,\ E=2+c\),
\(L=3/2\), and set
\[
 X(t)=
 \begin{cases}
    M(1-t)^2+E+1-t,&0\le t\le1,\\
    E-c(t-1)-(t-1)^3,&1\le t\le2,\\
    3-t,&2\le t\le3.
 \end{cases}
\]
Write \(Y(t)=X(3-t)\) in this proof, and take
\(F(t)=\int_0^t (X(u),1,Y(u))\,du=(A(t),t,B(t))\).
The vector field is continuous, with \(X\) decreasing
and \(Y\) increasing.

\paragraph{Endpoint orientation.}
Use bars for means over \([0,s]\). It suffices to check that
\[
        m_s(t)=\frac{Y(t)-\bar Y_s}{\bar X_s-X(t)}
                     \qquad(s\le t\le3,\ s>0)
\]
increases strictly. Indeed its increase gives a positive
determinant with the prefix mean and any two later ordered
tangents. Integration and reflection give both endpoint tests.
The sign of its derivative is that of \(p(t)-m_s(t)\), where
\(p=Y'/(-X')\). On the left piece \(p=1/(1+2M(1-t))\) is
strictly increasing. Thus the earlier secant ratios, and hence
the prefix ratio, are smaller.

On the middle piece
\[
      p(t)=\frac{c+3(2-t)^2}{c+3(t-1)^2}\ge 1/31,\qquad
      m_s(t)\le E/(M/6-E)<1/31 ,
\]
using \(\bar X_s\ge M/6\). On the right \(p=1+2M(t-2)\)
is increasing from 1. For \(s\le2\) combine the strict bound
at 2 with the secant ratio from 2 to \(t\). For \(s>2\)
split the prefix into \([0,2]\) and \([2,s]\).
In each case mixing ratios weights them by their positive
horizontal differences. This proves the required inequalities.

\paragraph{Reduction to an odd function.}
Write \(D=A-B,\ S=A+B\) and let \(R\) exchange the first
and last coordinates. Direct integration yields
\[
 D(1)=1521/10,\quad D(L)-D(1)=39/160,\quad
 S(1)=1531/10,\quad S(L)=1549/10.
\]
Set \(H=624,\ q=H/(1+H)=D(1)/D(L)\), and \(r=qL=936/625\).
The prescribed ratios give heights \((1,H,H\beta,\beta)\)
for some \(\beta>0\). With cuts \((x,L,3-z)\), reflection
reduces the balance to
\begin{equation}\label{eq:odd}
              F(x)-qF(L)=\beta R(F(z)-qF(L)).
\end{equation}
The central coordinate gives \(x-r=\beta(z-r)\). Both \(x,z\)
lie in \((0,r)\), since otherwise the first minus the last
coordinate would contradict \(D(t)\ge D(r)>qD(L)\) for
\(r\le t\le L\). Here \(D\) is increasing and strictly concave
on \([0,L]\).

For \(0<t<r\) set
\[
    W(t)=\frac{D(t)-qD(L)}{t-r},\quad
    U(t)=\frac{S(t)-qS(L)}{t-r},\quad
    N_G(t)=(t-r)G'(t)-G(t)+qG(L).
\]

The tangent-line bound from strict concavity gives \(N_D<0\)
throughout \((0,L)\). Thus \(W'=N_D/(t-r)^2<0\), with range
\((-\infty,d)\), \(d=D(L)/L\), and \(W(1)=0\). Write \(T=W^{-1}\).
The difference and the sum of the outside coordinates
in~\eqref{eq:odd} give \(W(x)=-W(z)\), \(U(x)=U(z)\).
Hence all solutions correspond exactly to zeros on \((-d,d)\)
of
\[
        Q(w)=\psi(w)-\psi(-w),\qquad \psi(w)=U(T(w)).
\]
Indeed \(x=T(w), z=T(-w)\) recover \(\beta=(x-r)/(z-r)>0\).

\paragraph{Exact count.}
At \(t=T(w)\) we have \(\psi'(w)=N_S(t)/N_D(t)\), and
\(N_S(1)=6/625>0\). Thus \(Q'(0)<0\).
As \(w\uparrow d\), \(\psi(w)\to S(L)/L>2E\).
For \(1<t<r\), \(U(t)<2E\), since \(S'\le2E\) on
\([1,L]\) and \(S(L)>2EL\). Hence \(Q\) becomes positive.

On each side of \(t=1\) put
\[
     a(t)=\frac{S''(t)}{-D''(t)}=\frac{p(t)-1}{p(t)+1},
      \qquad K(t)=N_S(t)+a(t) N_D(t).
\]
Direct differentiation gives
\[
 K'=a'N_D,\qquad
 \psi''(w)=\frac{(t-r)^3}{N_D(t)^3}(-D''(t))K(t).
\]
For \(t<1\), \(a\) increases to zero, so \(K(t)>N_S(1)>0\).
For \(1<t<L\), \(a\) decreases to zero, so
\(K(t)<K(L)=(1-q)(LS'(L)-S(L))<0\).
It follows that \(Q''(w)>0\) for \(0<w<d\).
There is just one positive root, simple. Oddness gives the
negative root and the central one, all simple.

At a solution the Jacobian of \(W(x)+W(z),\,U(x)-U(z)\)
in \(x,z\) has determinant \(-W'(x)W'(z)Q'(w)\ne0\).
For nearby outer log ratios, use the two corresponding \(q\)'s
separately in the left and right functions, and recover the
positive scale from the central coordinate. The implicit function
theorem gives a local right inverse for the two-ratio map, hence
regularity. Keeping the middle position as a third output
preserves the same nonsingular minor. Properness from
Lemma~\ref{lem:proper} excludes new branches from elsewhere,
so the count is locally constant.
\end{proof}

This example concerns incomplete height data. With all ratios
specified the strict ordering of an entire fiber is unconditional
under \(\PH\). The projected arc separates this order property
from uniqueness and from the question of how many points survive
the final scalar test.

\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.

\end{document}